\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools}
\usepackage{needspace}
\usepackage{array}
\usepackage{fancyvrb}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{220F}{\ensuremath{\prod}}
\DeclareUnicodeCharacter{2211}{\ensuremath{\sum}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\neq}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2A06}{\ensuremath{\bigsqcup}}
\DeclareUnicodeCharacter{2B1D}{\ensuremath{\cdot}}
\DeclareUnicodeCharacter{1D65}{\textsubscript{v}}
\DeclareUnicodeCharacter{1DA0}{\textsuperscript{f}}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{211A}{\ensuremath{\mathbb{Q}}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb{R}}}
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\DeclareUnicodeCharacter{03B2}{\ensuremath{\beta}}
\DeclareUnicodeCharacter{2016}{\ensuremath{\Vert}}
\DeclareUnicodeCharacter{2082}{\textsubscript{2}}
\DeclareUnicodeCharacter{208A}{\textsubscript{+}}
\DeclareUnicodeCharacter{2102}{\ensuremath{\mathbb{C}}}
\DeclareUnicodeCharacter{2124}{\ensuremath{\mathbb{Z}}}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns,calc,decorations.pathreplacing}
\usepackage{enumitem}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\T}{\mathbb{T}}

\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Ralg}{\mathbb{R}_{\mathrm{alg}}}

\newcommand{\SB}{\mathrm{SB}}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\spn}{span}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\supp}{supp}

\newcommand{\MSO}{\mathrm{MSO}}

\newcommand{\Acc}{\mathrm{Acc}}
\newcommand{\Aneg}{\mathcal{A}_{\le 0}}
\newcommand{\Apos}{\mathcal{A}_{>0}}
\newcommand{\Azero}{\mathcal{A}_{0}}
\newcommand{\Ggam}{G_\gamma}
\newcommand{\Tzero}{T_\gamma^0}
\newcommand{\thetat}{\tilde\theta}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\Reg}{Reg}
\usetikzlibrary{patterns,decorations.pathreplacing}
\hypersetup{
  pdftitle={The monadic theory of non-degenerate simple linear recurrence values is decidable for three dominant roots},
  pdfauthor={Dave Goel}
}

\title[MSO of linear recurrence values]{The monadic theory of non-degenerate simple linear recurrence values is decidable for three dominant roots}
\author{Dave Goel}
\subjclass[2020]{Primary 03B25, 11B37; Secondary 03D05, 68Q45, 11J86, 37A45}
\keywords{monadic second-order logic, linear recurrence sequences, decidability, prodisjunctive words, toric words, effective Subspace theorem, linear forms in logarithms}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize First version: December 9, 2026. This version: December 9, 2026.
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Let $u$ be a non-degenerate simple integer linear recurrence. By work of Elgot and Rabin and of Nieuwveld and Ouaknine, the monadic second-order theory of the natural numbers with their order and the non-negative values of $u$ is decidable when $u$ has one or two dominant roots; with four or more, open instances of the Skolem Problem reduce to it. Like Nieuwveld and Ouaknine, we use only classical tools to prove that this theory, and its analogue over the integers with all values of $u$, is decidable when $u$ has three dominant roots, the first case their theorem left open. Building on the effective Subspace theorem of Alpöge (2026), which removes this Skolem obstruction, we prove both theories decidable, for every number of dominant roots, when no product of powers of the normalized dominant roots is a nontrivial root of unity. Examples of order~$8$ show where these methods stop.
\end{abstract}

\section{Introduction}\label{sec:intro}

The monadic second-order theory of $(\N;<)$ is decidable by Büchi's theorem~\cite{Buchi62}, and the question of which unary predicates $P\subseteq\N$ preserve decidability when added to it goes back to Elgot and Rabin~\cite{ElgotRabin66}. They showed, through their contraction method, that $\MSO(\N;{<},P)$ is decidable for the powers of a fixed integer and for the factorials, and Semënov~\cite{Semenov84} proved decidability for every effectively almost-periodic predicate. Berthé, Karimov, Nieuwveld, Ouaknine, Vahanwala and Worrell~\cite{BKNOVW24} connected these questions to arithmetic predicates and to toric words~\cite{BKOVW25}, and Nieuwveld and Ouaknine~\cite{NO25} studied predicates of dynamical origin: the sets of non-negative values of integer linear recurrence sequences.

Throughout, $u=(u_n)_{n\ge0}$ is an integer linear recurrence sequence (LRS) of minimal order $k\ge1$,
\[
u_{n+k}=a_{k-1}u_{n+k-1}+\dots+a_0u_n\qquad(a_i\in\Z,\ a_0\ne0),
\]
which is \emph{simple}, that is, its characteristic roots $\lambda_1,\dots,\lambda_k$ are distinct, and \emph{non-degenerate}, that is, no quotient $\lambda_i/\lambda_j$ with $i\ne j$ is a root of unity. Then $u_n=\sum_{j=1}^k\alpha_j\lambda_j^n$ with nonzero algebraic $\alpha_j$. We consider the value predicates
\[
P_u:=\{u_n:\ n\in\N\}\cap\N\subseteq\N\qquad\text{and}\qquad R_u:=\{u_n:\ n\in\N\}\subseteq\Z .
\]
Let $R:=\max_j|\lambda_j|$, and index the roots so that $\lambda_1,\dots,\lambda_r$ are exactly those of modulus $R$; these are the \emph{dominant} roots. For $r=1$, decidability of $\MSO(\N;{<},P_u)$ follows from the contraction method of Elgot and Rabin, and Nieuwveld and Ouaknine proved it for $r=2$~\cite[Theorem~1]{NO25}, together with that of $\MSO(\Z;0,{<},R_u)$~\cite[Corollary~2]{NO25}. For $r\ge4$ they observed that open instances of the Skolem Problem (see the survey~\cite{Survey26}) reduce to these questions~\cite[Section~4]{NO25}, and the case of more than two dominant roots, in particular $r=3$, is listed as open in~\cite[Section~6]{BKNOVW24}. Richer signatures lose decidability: Karimov, Nieuwveld and Ouaknine~\cite{KNO26} showed that the first-order theories of $(\N;+,P_u)$ and of $(\N;{<},n\mapsto\max(0,u_n))$ are undecidable already for two dominant roots; this is why we consider the monadic theory of the order alone.

\emph{The dominant torus.} Put $\gamma:=(\lambda_1/R,\dots,\lambda_r/R)$, a point of the torus $(S^1)^r$, and let $\Ggam$ be the closure of $\{\gamma^n:\ n\in\N\}$, a compact abelian group. It is connected exactly when no product $\prod_j(\lambda_j/R)^{m_j}$ with $m\in\Z^r$ is a root of unity other than $1$; in general it is a union of $q_0$ translates of a torus $\T^D$. We call $\Ggam$ the dominant group of~$u$, and, when it is connected, the dominant torus.

\begin{theorem}\label{thm:main-r3}
Let $u$ be a non-degenerate simple integer linear recurrence sequence with at most three dominant roots. Then $\MSO(\N;{<},P_u)$ and $\MSO(\Z;0,{<},R_u)$ are decidable.
\end{theorem}

Building on an effective Subspace theorem of Alpöge~\cite{Alp} (Theorem~\ref{thm:subspace}), posted on December~7, 2026, as a Lean~4 statement, we also prove the following.

\begin{theorem}\label{thm:main-connected}
Let $u$ be a non-degenerate simple integer linear recurrence sequence whose dominant group $\Ggam$ is connected. Then $\MSO(\N;{<},P_u)$ and $\MSO(\Z;0,{<},R_u)$ are decidable.
\end{theorem}

When $\Ggam$ is connected, there is no restriction on the order $k$, on the number $r$ of dominant roots, or on the dimension $D$ of the dominant torus. The cases $r=1$ and $r=2$ were known~\cite{ElgotRabin66,NO25}; for $r=2$ the dominant group is always connected. For $r=3$ the dominant roots are $\sigma R$, with $\sigma\in\{1,-1\}$, and $Re^{\pm i\theta_0}$, so that $u_n=\alpha_1(\sigma R)^n+2\operatorname{Re}\big(\alpha_2R^ne^{in\theta_0}\big)$ up to terms of smaller exponential order; the dominant group is disconnected exactly when $\sigma=-1$. The case $r=3$ was left open in~\cite[Section~4]{NO25}, where the development ``would have to be significantly altered at various junctures''; we settle it in Section~\ref{sec:r3}, where, for a disconnected group, the hypothesis of Theorem~\ref{thm:main-cases}(3)(b) below turns out to hold automatically. For at most three dominant roots our proof uses only classical tools: as in~\cite{NO25} for two dominant roots, Baker's theory of linear forms in logarithms~\cite{Baker66} gives the growth and separation bounds we need (Proposition~\ref{prop:classical}). Figure~\ref{fig:before-after} and Table~\ref{tab:before-after} compare the results of this paper with what was known.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.42cm,y=0.78cm,font=\scriptsize]
\tikzset{
  known/.style={draw=black!55, line width=0.4pt, fill=green!40},
  derived/.style={draw=black!55, line width=0.4pt, fill=green!60!black!55},
  newyes/.style={draw=black!55, line width=0.4pt, fill=green!45!black},
  open/.style={draw=black!55, line width=0.4pt, fill=black!6},
  alp/.style={postaction={pattern=north east lines, pattern color=black!45}},
  none/.style={draw=black!55, line width=0.4pt, pattern=dots, pattern color=black!30},
  lab/.style={align=center, font=\tiny, inner sep=0.5pt},
  newlab/.style={align=center, font=\tiny\bfseries, text=white, inner sep=0.5pt},
}
\newcommand{\FigQ}[2]{\node[font=\normalsize] at (#1,#2) {?};}
\foreach \px/\ttl in {0/{BEFORE (\cite{NO25})}, 4.3/{AFTER (this paper)}} {
  \begin{scope}[shift={(\px,0)}]
    \node[font=\footnotesize\bfseries] at (2,4.45) {\ttl};
    \foreach \x/\lab in {0.5/{$r=1$}, 1.5/{$r=2$}, 2.5/{$r=3$}} {\node at (\x,-0.35) {\lab};}
    \draw[none] (0,0) rectangle (1,2); \node[lab] at (0.5,1) {cannot\\occur};
    \draw[none] (1,0) rectangle (2,3); \node[lab] at (1.5,1.5) {cannot\\occur};
    \draw[none] (2,0) rectangle (3,1); \node[lab] at (2.5,0.5) {cannot\\occur};
    \draw[known] (0,3) rectangle (1,4); \node[lab] at (0.5,3.5) {decidable\\\cite{ElgotRabin66}};
    \draw[known] (0,2) rectangle (1,3); \node[lab] at (0.5,2.5) {decidable\\\cite{ElgotRabin66}};
    \draw[known] (1,3) rectangle (2,4); \node[lab] at (1.5,3.5) {decidable\\\cite{NO25}};
  \end{scope}
}
\foreach \y in {1,2,3} { \draw[open] (2,\y) rectangle (3,\y+1); \FigQ{2.5}{\y+0.5} }
\foreach \y in {0,1,2,3} { \draw[open] (3,\y) rectangle (4,\y+1); \FigQ{3.5}{\y+0.5} }
\begin{scope}[shift={(4.3,0)}]
\draw[newyes] (2,3) rectangle (3,4); \node[newlab] at (2.5,3.5) {decidable\\{\mdseries(Thm~\ref*{thm:main-r3})}};
\draw[newyes,alp] (3,3) rectangle (4,4); \node[newlab,fill=green!45!black,inner sep=1pt] at (3.5,3.5) {decidable\\{\mdseries(Thm~\ref*{thm:main-connected})}};
\draw[derived] (2,2) rectangle (3,3); \node[lab] at (2.5,2.5) {decidable\\(Thm~\ref*{thm:main-r3})};
\draw[derived,alp] (3,2) rectangle (4,3); \node[lab,fill=green!60!black!55,inner sep=1pt] at (3.5,2.5) {decidable\\(Thm~\ref*{thm:main-cases})};
\draw[newyes] (2,1) rectangle (3,2); \node[newlab] at (2.5,1.5) {decidable\\{\mdseries(Thm~\ref*{thm:main-r3})}};
\draw[newyes,alp] (3,1.5) rectangle (4,2); \node[newlab,fill=green!45!black,inner sep=1pt] at (3.5,1.75) {under (b)};
\draw[open] (3,1) rectangle (4,1.5); \node at (3.5,1.25) {?};
\draw[open] (3,0) rectangle (4,1); \node[lab] at (3.5,0.5) {\normalsize ?\\[-1pt]\tiny(Prop.~\ref{prop:limits})};
\end{scope}
\foreach \y/\lab in {3.5/{connected $\Ggam$}, 2.5/{no zero-reaching}, 1.5/{zero-reaching,\\no positive}, 0.5/{mixed}} {
  \node[anchor=east, font=\scriptsize, align=right] at (-0.06,\y) {\lab};
}
\node at (3.5,-0.35) {$r\ge4^{*}$};
\node at (7.8,-0.35) {$r\ge4^{\dagger}$};
\draw[decorate,decoration={brace,amplitude=3pt}] (-1.97,0.05) -- (-1.97,2.95) node[midway,left=3pt,rotate=90,anchor=south,font=\scriptsize] {disconnected $\Ggam$};
\end{tikzpicture}
\caption{Decidability of $\MSO(\N;{<},P_u)$ for non-degenerate simple integer linear recurrences, before (left) and after (right) this paper. Columns: the number $r$ of dominant roots. Rows: the dominant group $\Ggam$ connected, or disconnected and classified by its components as in Theorem~\ref{thm:main-cases} (a component is positive if $F_a>0$ everywhere, and zero-reaching if $F_a$ takes both positive and non-positive values; ``mixed'' means both kinds occur, which needs odd $r\ge5$). Pale green: decidable before; medium green: new, by the route of~\cite{NO25}, carried out in Section~\ref{sec:neverzero}; dark green: new (Theorems~\ref{thm:main-r3} and~\ref{thm:main-connected}; Theorem~\ref{thm:main-cases}(3)(b) under its hypothesis); hatched cells and ${}^{\dagger}$: built on the effective Subspace theorem of~\cite{Alp}, while the columns $r\le3$ use classical tools only; grey ``?'': open; ${}^{*}$: for $r\ge4$, open instances of the Skolem Problem reduce to the question~\cite[Section~4]{NO25}; ``under (b)'': decidable under hypothesis~(b) of Theorem~\ref{thm:main-cases}(3) (no lower resonant partner, Definition~\ref{def:nolowerpartner}), and open (``?'') when (b) fails; dotted: cannot occur (Remark~\ref{rem:cannotoccur}).}
\label{fig:before-after}
\end{figure}

\emph{Components.} Write $v_n:=\sum_{j\le r}\alpha_j\lambda_j^n$ for the dominant part of $u$. Along each residue class $n\equiv a\pmod{q_0}$ one has $v_n=R^nF_a(n\thetat)$ for a fixed angle vector $\thetat\in\T^D$ and a nonzero real trigonometric polynomial $F_a$ on $\T^D$ (Section~\ref{sec:prelim}). We call the component $a$ \emph{negative} if $F_a\le0$ everywhere, \emph{positive} if $F_a>0$ everywhere, and \emph{zero-reaching} otherwise; let $\Aneg$, $\Apos$, $\Azero$ be the three sets of components. Figure~\ref{fig:components} shows a positive and a zero-reaching component side by side.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.05cm,y=0.33cm,font=\small]
  \draw[black!40,->] (0,0) -- (6.65,0) node[right,black] {$x$};
  \draw[black!40,->] (0,-8.8) -- (0,12) ;
  \foreach \yy in {-8,-4,4,8} { \draw[black!40] (-0.06,\yy) -- (0.06,\yy) node[left=2pt,black] {\scriptsize $\yy$}; }
  \node[left=2pt] at (0,0) {\scriptsize $0$};
  \foreach \xx/\lab in {3.14159/{$\pi$}, 6.28318/{$2\pi$}} { \draw[black!40] (\xx,0.25) -- (\xx,-0.25) node[below,black] {\scriptsize \lab}; }
  \fill[red!25] (0,0) -- plot[domain=0:0.416,samples=30] (\x,{(2*cos(\x r)+1)^2-8}) -- (0.416,0) -- cycle;
  \fill[red!25] (5.867,0) -- plot[domain=5.867:6.2832,samples=30] (\x,{(2*cos(\x r)+1)^2-8}) -- (6.2832,0) -- cycle;
  \draw[green!45!black, line width=1pt] plot[domain=0:6.2832,samples=200] (\x,{(2*cos(\x r)+1)^2+2});
  \node[green!45!black] at (3.14159,7.6) {$F_0$ (even $n$): $2\le F_0\le 11$};
  \draw[red!70!black, line width=1pt] plot[domain=0:6.2832,samples=200] (\x,{(2*cos(\x r)+1)^2-8});
  \node[red!70!black, anchor=west] at (1.35,-2.6) {$F_1$ (odd $n$): $-8\le F_1\le 1$};
\end{tikzpicture}
\caption{The two components of the recurrence $u_n=5(-25)^n+4\operatorname{Re}((15+20i)^n)+2\operatorname{Re}((-7+24i)^n)$ of Proposition~\ref{prop:limits}(1). Here $R=25$, the dominant group is isomorphic to $\{\pm1\}\times S^1$ ($D=1$, $q_0=2$), and $v_n=25^nF_{n\bmod 2}(n\varphi)$ with $e^{i\varphi}=(3+4i)/5$ and $c=\cos x$: $F_0(x)=(2c+1)^2+2$ is positive everywhere, while $F_1(x)=(2c+1)^2-8$ is positive only on the shaded arcs near $x=0$. Since all five roots are dominant, $u_n=v_n$: the even-indexed terms are all positive, and the odd-indexed ones are positive exactly when $\cos(n\varphi)>(2\sqrt2-1)/2$.}
\label{fig:components}
\end{figure}

For at most three dominant roots the proof of the following theorem uses only classical tools (Proposition~\ref{prop:classical}); for four or more it builds on Theorem~\ref{thm:subspace}.

\begin{theorem}\label{thm:main-cases}
Let $u$ be a non-degenerate simple integer linear recurrence sequence with $R>1$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $\Apos=\Azero=\emptyset$, then $P_u$ is finite and computable.
\item If $\Apos\ne\emptyset$ and $\Azero=\emptyset$, then $\MSO(\N;{<},P_u)$ is decidable.
\item Suppose $\Apos=\emptyset$ and $\Azero\ne\emptyset$, and either
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Ggam$ is connected, or
\item $u$ has no lower resonant partner in the sense of Definition~\ref{def:nolowerpartner}.
\end{enumerate}
Then the increasing enumeration of $P_u$ is effectively prodisjunctive, and $\MSO(\N;{<},P_u)$ is decidable.
\end{enumerate}
\end{theorem}

Here, with $p_0<p_1<\cdots$ the elements of $P_u$ when it is infinite, the sequence $\langle p_m\rangle$ is \emph{prodisjunctive} if, for every $M\ge2$, every finite word over the residues that $p_m\bmod M$ takes infinitely often occurs infinitely often in $\langle p_m\bmod M\rangle$; it is \emph{effectively} prodisjunctive if, moreover, these residues, the index from which only they occur, and the sequence $\langle p_m\bmod M\rangle$ are computable (Section~\ref{ss:mso}). Roughly, hypothesis~(b) says that no zero-reaching component $F_a$ has a resonant partner, on any component, that agrees with $F_a$ to leading order near its zero set and lies below it; it is semi-decidable (Remark~\ref{rem:checkable}). When $\Ggam$ is connected there is one component, so one of (1), (2), (3)(a) applies; this gives Theorem~\ref{thm:main-connected} (Section~\ref{ss:proofs-connected}). The case not covered is that of a disconnected group with a zero-reaching component and either a positive component, or no positive component and hypothesis~(b) failing; it requires at least four dominant roots (Section~\ref{sec:r3}). The method cannot be extended to all of it:

\needspace{8\baselineskip}
\begin{proposition}\label{prop:limits}\mbox{}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The sequence $u_n=5(-25)^n+4\operatorname{Re}\big((15+20i)^n\big)+2\operatorname{Re}\big((-7+24i)^n\big)$ is a non-degenerate simple integer linear recurrence of order $5$ with $D=1$ and $q_0=2$, with one positive and one zero-reaching component. No non-degenerate simple integer linear recurrence of order at most $4$ has both kinds of component.
\item There are non-degenerate simple integer linear recurrences of order $8$, with $7$ dominant roots and $q_0=2$, one with $D=2$ and one with $D=1$, with one positive and one zero-reaching component, for which the residues $p_m\bmod 4$ of the increasing enumeration of $P_u$ take each of the values $1$ and $3$ infinitely often, while the block $1,1,1$ never occurs. In particular this enumeration is not prodisjunctive.
\end{enumerate}
\end{proposition}

\begin{table}[t]
\caption{Monadic theories of value sets of non-degenerate simple integer linear recurrences: what was known and what is proved here.}
\label{tab:before-after}
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.75cm}>{\raggedright\arraybackslash}p{4.8cm}>{\raggedright\arraybackslash}p{5.95cm}@{}}
\toprule
 & Before & After (this paper) \\
\midrule
$\MSO(\N;{<},P_u)$ & one dominant root (Elgot–Rabin contraction~\cite{ElgotRabin66}); two dominant roots~\cite[Theorem~1]{NO25} & three dominant roots, every $\Ggam$, with classical tools (Theorem~\ref{thm:main-r3}). Building on~\cite{Alp}: connected $\Ggam$, every number of dominant roots (Theorem~\ref{thm:main-connected}); no zero-reaching component, every $\Ggam$ (Theorem~\ref{thm:main-cases}(1)--(2), route of~\cite{NO25}); no positive and some zero-reaching component, under hypothesis~(b) (Theorem~\ref{thm:main-cases}(3)(b)) \\
\addlinespace
$\MSO(\Z;0,{<},R_u)$ & two dominant roots~\cite[Corollary~2]{NO25} & three dominant roots, every $\Ggam$, with classical tools (Theorem~\ref{thm:main-r3}). Building on~\cite{Alp}: connected $\Ggam$, every number of dominant roots (Theorem~\ref{thm:main-connected}) \\
\addlinespace
limits of the method & -- & positive and zero-reaching components together: prodisjunctivity fails for explicit recurrences of order $8$ (Proposition~\ref{prop:limits}) \\
\bottomrule
\end{tabular}
\end{table}

\emph{What is new, and what is not.} For four or more dominant roots, our proofs rest on this one statement of Alpöge~\cite{Alp}, the effective Subspace theorem above; for at most three dominant roots they use only classical tools (Proposition~\ref{prop:classical}). We use this statement in the form of the companion paper~\cite[Theorem~2.1]{AB} (Theorem~\ref{thm:subspace}), which reproduces its Lean text~\cite[Appendix~B]{AB}. Through the effective $S$-unit theorem that~\cite{AB} derives from it~\cite[Theorem~3.1]{AB}, it bounds the zeros of exponential sums in the characteristic roots (Lemma~\ref{lem:zero}) and gives effective growth and separation of the values of $u$ (Theorem~\ref{thm:growth}); in particular, beyond a computable threshold, $u_n$ has the sign of its dominant part $v_n$ (Corollary~\ref{cor:sign}). This is what removes the Skolem obstruction at $r\ge4$; the cells of Figure~\ref{fig:before-after} that stay open have another cause (Section~\ref{sec:discussion}). The archive~\cite{Alp} also states the decidability of the Skolem Problem and of the Positivity Problem for simple recurrences, and a decision procedure for $\MSO(\Z;0,{<},R_u)$ decides the Positivity Problem for $u$, since the sentence $\exists x\,(x<0\wedge R_u(x))$ says that $u$ takes a negative value. (The predicate $P_u$ forgets the negative values of $u$. But $-u$ is again a non-degenerate simple integer linear recurrence, and $P_{-u}$ contains a positive number exactly when $u$ takes a negative value; so deciding $\MSO(\N;{<},P_{-u})$ decides the Positivity Problem for $u$ as well.) None of these consequences is new here; for at most three dominant roots they also follow, with classical tools, from~\cite[Theorem~6]{Vahanwala26}. With Corollary~\ref{cor:sign}, Theorem~\ref{thm:main-cases}(1) is immediate, and (2) follows by the route of~\cite{NO25}, which writes the residues of $P_u$ as a transduction of an effectively almost-periodic toric word; we include the argument, since~\cite{NO25} states it for $r=2$.

The new part is case (3): components on which the dominant part reaches zero. There the sorting window of case (2) (Section~\ref{sec:neverzero}, Step~1) is unbounded, and we follow the prodisjunctivity route of Nieuwveld and Ouaknine~\cite[Lemmas~15--16]{NO25}. Their continuous pattern lemma is for $D=1$ and two dominant roots~\cite[Lemmas~19--21]{NO25}; we prove it on a torus of every dimension $D$ (Theorems~\ref{thm:averaging} and~\ref{thm:pattern}), by a discrete-to-continuous averaging principle (Theorem~\ref{thm:averaging}), effective Kronecker equidistribution (Lemma~\ref{lem:kronecker}), a grid exclusion argument of Milnor–Thom type (Lemma~\ref{lem:grid}), and an induction over polar cones at the zero locus (proof of Theorem~\ref{thm:pattern}). Theorem~\ref{thm:main-cases}(3)(b) extends this to disconnected groups under a local hypothesis on the zero sets of the components (Definition~\ref{def:nolowerpartner}), which holds automatically for three dominant roots. In particular, the case of three dominant roots, open after~\cite{NO25}, is settled completely (Theorem~\ref{thm:main-r3}), with classical tools only. For $r\le3$ the dominant torus has dimension $D\le1$ (Section~\ref{sec:r3}), so the proof of Theorem~\ref{thm:main-r3} uses Sections~\ref{sec:zero} and~\ref{sec:disconnected} only with $D\le1$, where every zero set is finite; the extension to every $D$ serves Theorem~\ref{thm:main-connected}, and Theorem~\ref{thm:main-cases} for $r\ge4$. Proposition~\ref{prop:limits} shows that the method cannot reach every disconnected group: when a positive and a zero-reaching component occur together, prodisjunctivity can fail.

\emph{Organization.} Section~\ref{sec:prelim} sets up the dominant group, the components, the background on monadic theories and the effective Subspace theorem. Section~\ref{sec:growth} proves growth, order and residue properties of the values, with a classical proof of growth and separation for at most three dominant roots (Proposition~\ref{prop:classical}). Section~\ref{sec:neverzero} treats cases (1) and (2), Section~\ref{sec:zero} case (3)(a) and Theorem~\ref{thm:main-connected}, Section~\ref{sec:disconnected} case (3)(b), Section~\ref{sec:r3} proves Theorem~\ref{thm:main-r3}, and Section~\ref{sec:limits} proves Proposition~\ref{prop:limits}. Section~\ref{sec:discussion} discusses what remains open. Appendix~\ref{app:lemmas} proves four analytic lemmas.

\section{Preliminaries}\label{sec:prelim}

\subsection{Linear recurrences}\label{ss:lrs}

We write $\N=\{0,1,2,\dots\}$, $\Qbar$ for the field of algebraic numbers in $\C$, and $\Ralg:=\R\cap\Qbar$. We write $S^1=\{z\in\C:\ |z|=1\}$ for the unit circle and $\T^D:=(\R/2\pi\Z)^D$ for the $D$-dimensional torus, written additively; $\mu$ denotes the normalized Haar probability measure on $\T^D$.

Throughout the paper, $\langle u_n\rangle_{n=0}^\infty$ is a \emph{non-degenerate, simple, integer-valued linear recurrence sequence} (LRS) of minimal order $k\ge1$:
\begin{equation}\label{eq:rec}
u_{n+k}=\sum_{i=0}^{k-1}a_iu_{n+i}\qquad(a_i\in\Z,\ a_0\ne0,\ u_0,\dots,u_{k-1}\in\Z),
\end{equation}
whose characteristic polynomial
\[
\chi_u(X)=X^k-\sum_{i=0}^{k-1}a_iX^i\in\Z[X]
\]
is separable, with roots $\lambda_1,\dots,\lambda_k\in\Qbar^\times$ such that $\lambda_i/\lambda_j$ is not a root of unity for any $i\ne j$. We say that $u$ satisfies~\eqref{eq:rec} \emph{with height $H$} if $|a_i|\le H$ and $|u_i|\le H$ for $0\le i<k$. We write the unique exponential-polynomial representation of $u$ as
\begin{equation}\label{eq:exppoly}
u_n=\sum_{j=1}^k\alpha_j\lambda_j^n\qquad\big(\alpha_j\in K^\times,\ K:=\Q(\lambda_1,\dots,\lambda_k)\big).
\end{equation}
We regard $K$ as a subfield of $\C$.

Let $R:=\max_{1\le j\le k}|\lambda_j|$ be the \emph{dominant modulus}, and index the \emph{dominant roots} as $\lambda_1,\dots,\lambda_r$, so that $|\lambda_j|=R$ for $1\le j\le r$ and $|\lambda_j|<R$ for $r<j\le k$. We split $u_n=v_n+r_n$ into its \emph{dominant part} and its \emph{non-dominant part},
\[
v_n:=\sum_{j=1}^r\alpha_j\lambda_j^n\in\R,\qquad r_n:=\sum_{j=r+1}^k\alpha_j\lambda_j^n\in\R.
\]
Whenever $R>1$, we choose explicit computable constants $C_r>0$ and $R_1\in[1,R)$ such that $|r_n|\le C_rR_1^n$ for all $n\ge0$. Since $R_1\ge1$, the bound $|r_{n_1}|+|r_{n_2}|\le2C_rR_1^{\max(n_1,n_2)}$ holds for all $n_1,n_2\ge0$.

We study the \emph{non-negative value set} and the \emph{full value set}
\[
P_u:=\{u_n:\ n\in\N\}\cap\N\subseteq\N,\qquad R_u:=\{u_n:\ n\in\N\}\subseteq\Z.
\]
When $P_u$ is infinite, $\langle p_m\rangle_{m=0}^\infty$ denotes its strictly increasing enumeration, $p_0<p_1<p_2<\cdots$.

\begin{remark}[The case $R\le1$]\label{rem:Rle1}
If $R\le1$, then $|a_0|=\prod_{j=1}^k|\lambda_j|\le1$ forces $|\lambda_j|=1$ for all $j$. By Kronecker's theorem~\cite{Kronecker1857} all $\lambda_j$ are then roots of unity, so non-degeneracy forces $k=1$ and $\lambda_1=\pm1$. Hence $P_u$ and $R_u$ are finite, and $\MSO(\N;{<},P_u)$ and $\MSO(\Z;0,{<},R_u)$ are decidable. We assume henceforth that $R>1$.
\end{remark}

\subsection{The dominant unit group}\label{ss:torus}

Set $\gamma:=(\lambda_1/R,\dots,\lambda_r/R)\in(S^1)^r$, and let $\Ggam:=\overline{\langle\gamma\rangle}\subseteq(S^1)^r$ be the closure of the subgroup generated by $\gamma$, a compact abelian Lie group. By Masser's theorem on multiplicative relations among algebraic numbers~\cite{Masser88}, the relation lattice
\[
\Lambda_\gamma:=\Big\{m\in\Z^r:\ \prod_{j=1}^r\gamma_j^{m_j}=1\Big\}
\]
is effectively computable. This yields:
\begin{itemize}
\item the finite component index $q_0:=[\Ggam:\Tzero]\ge1$, where $\Tzero$ is the identity component of $\Ggam$;
\item an isomorphism $\Tzero\cong\T^D$, where $D:=r-\rank(\Lambda_\gamma)\ge0$, which we fix and use to identify $\Tzero$ with $\T^D$;
\item an angle vector $\theta=(\theta_1,\dots,\theta_D)$ in $\T^D$ that represents $\gamma^{q_0}\in\Tzero$, whose exponentials $e^{i\theta_1},\dots,e^{i\theta_D}$ are algebraic numbers, such that $1,\theta_1/(2\pi),\dots,\theta_D/(2\pi)$ are linearly independent over $\Q$ and $\overline{\langle\theta\rangle}=\T^D$; together with a fixed lift $\thetat\in\T^D$ with $q_0\thetat=\theta$ and $e^{i\thetat_1},\dots,e^{i\thetat_D}$ algebraic;
\item an explicit $\Ralg$-algebraic embedding $\Ggam=\bigsqcup_{a=0}^{q_0-1}\gamma^a\Tzero\hookrightarrow(S^1)^r\subset\R^{2r}$.
\end{itemize}

We define the real trigonometric polynomial $F\colon\Ggam\to\R$ by $F(z_1,\dots,z_r):=\sum_{j=1}^r\alpha_jz_j$, and, for each component $a\in\{0,\dots,q_0-1\}$, the function $F_a\colon\T^D\to\R$ by $F_a(z):=F(\gamma^a\cdot(z-a\thetat))$; here $z-a\thetat\in\T^D$ is read in $\Tzero$ through the fixed isomorphism, and the product is taken in $\Ggam$. For $n\equiv a\pmod{q_0}$, the point $n\thetat-a\thetat=\frac{n-a}{q_0}\theta$ represents $\gamma^{n-a}\in\Tzero$, so that $F_a(n\thetat)=F(\gamma^n)$. Since $v_n=\sum_{j\le r}\alpha_j\lambda_j^n=R^nF(\gamma^n)$, this gives
\begin{equation}\label{eq:vF}
v_n=R^nF_{n\bmod q_0}(n\thetat)\qquad(n\ge0).
\end{equation}
The form in which we use~\eqref{eq:vF} is the following: for $n\in\N$, $a:=n\bmod q_0$ and $d\in\Z$ with $n+d\ge0$,
\begin{equation}\label{eq:shift}
v_{n+d}=R^n\cdot R^dF_{(a+d)\bmod q_0}(n\thetat+d\thetat).
\end{equation}
Because $u$ is non-degenerate, $\gamma_i/\gamma_j$ is never a root of unity for $i\ne j$, so the characters $z\mapsto z_j$ restricted to $\Tzero$ are pairwise distinct. Hence every $F_a\colon\T^D\to\R$ is a nonzero real trigonometric polynomial with coefficients in $\Ralg$.

By Tarski--Seidenberg quantifier elimination over $\Ralg$~\cite{Tarski51,Seidenberg54} (see~\cite{BCR98}), we effectively partition $\{0,\dots,q_0-1\}$ into
\begin{align*}
\Aneg&:=\Big\{a:\ \max_{z\in\T^D}F_a(z)\le0\Big\},\qquad
\Apos:=\Big\{a:\ \min_{z\in\T^D}F_a(z)>0\Big\},\\
\Azero&:=\Big\{a:\ \min_{z\in\T^D}F_a(z)\le0<\max_{z\in\T^D}F_a(z)\Big\}.
\end{align*}
For each $a\in\Azero$ we write
\[
Z(F_a):=\{z\in\T^D:\ F_a(z)=0\}\qquad\text{and}\qquad Z_+(F_a):=Z(F_a)\cap\overline{\{z\in\T^D:\ F_a(z)>0\}}.
\] Under the embedding $\T^D\cong(S^1)^D\subset\R^{2D}$ the sets $Z(F_a)$ are real-algebraic, and we speak of their dimension $\dim_\R$ and of their irreducible real-algebraic components~\cite{BCR98}. For a real-algebraic set $Z\subseteq\T^D$ of dimension $k_0$, we write $\Reg_{k_0}(Z)$ for the set of points of $Z$ near which $Z$ is a real-analytic submanifold of dimension $k_0$, and $\mathrm{Sing}_{k_0}(Z):=Z\setminus\Reg_{k_0}(Z)$.

\subsection{Monadic second-order logic and infinite words}\label{ss:mso}

Let $\Sigma$ be a finite alphabet. An infinite word $w\in\Sigma^\omega$ is \emph{recursive} if $n\mapsto w_n$ is computable. Following~\cite{NO25}, for a recursive word $w$ we write $\Acc_w$ for the \emph{acceptance problem} of $w$: given a deterministic Muller automaton over $\Sigma$, decide whether it accepts $w$. Changing a finite prefix of $w$ does not affect the decidability of $\Acc_w$. For $P\subseteq\N$, the \emph{characteristic word} of $P$ is the word over $\{0,1\}$ whose letter at position $n$ is $1$ if and only if $n\in P$. By B\"uchi's theorem~\cite{Buchi62}, the theory $\MSO(\N;{<},P)$ is decidable if and only if $\Acc$ is decidable for the characteristic word of $P$.

\emph{Contraction.} Following~\cite{NO25}, a set $P\subseteq\N$ with increasing enumeration $\langle p_m\rangle$ is \emph{effectively sparse} if for every $G\ge0$ one can compute $M_0$ such that $p_{m+1}-p_m\ge G$ for all $m\ge M_0$. We use the contraction method of Elgot and Rabin~\cite{ElgotRabin66} in the following form.

\begin{proposition}[{\cite[Proposition~8]{NO25}}]\label{prop:contraction}
Let $P\subseteq\N$ be infinite, recursive and effectively sparse, with increasing enumeration $\langle p_m\rangle_{m=0}^\infty$. If $\Acc_{\langle p_m\bmod M\rangle_{m=0}^\infty}$ is decidable uniformly in $M\ge2$, then $\MSO(\N;{<},P)$ is decidable.
\end{proposition}

\emph{Almost periodic words.} A word $w\in\Sigma^\omega$ is \emph{almost periodic} if for every finite word $v$ that occurs in $w$ there is $K\in\N$ such that $v$ occurs in every factor of $w$ of length $K$. It is \emph{effectively almost periodic} if it is recursive and, given a finite word $v$, one can decide whether $v$ occurs in $w$ and, if it does, compute such a $K$.

\begin{theorem}[Sem\"enov~\cite{Semenov84}]\label{thm:semenov}
If $w$ is effectively almost periodic, then $\Acc_w$ is decidable.
\end{theorem}

\emph{Prodisjunctive sequences.} The following notion is that of Nieuwveld and Ouaknine~\cite[Definition~3]{NO25}. Let $\langle p_m\rangle_{m=0}^\infty$ be an infinite sequence of integers and, for $M\ge2$, let $S_M$ be the set of residues $s\in\{0,\dots,M-1\}$ such that $p_m\equiv s\pmod M$ for infinitely many $m$. The sequence is \emph{prodisjunctive} if, for every $M\ge2$, every finite word over $S_M$ occurs infinitely often as a factor of $\langle p_m\bmod M\rangle_{m=0}^\infty$. It is \emph{effectively prodisjunctive} if, in addition, for every $M\ge2$ the sequence $\langle p_m\bmod M\rangle$ is computable and the set $S_M$ and the least threshold $N_M$ with $(p_m\bmod M)\in S_M$ for all $m\ge N_M$ are computable. A word $w\in\Sigma^\omega$ is \emph{disjunctive} if every finite word over $\Sigma$ occurs in $w$.

\begin{theorem}[{\cite[Theorem~5]{NO25}, \cite[Theorem~3.5]{BKNOVW24}}]\label{thm:disjunctive}
If $w\in\Sigma^\omega$ is recursive and disjunctive, then $\Acc_w$ is decidable.
\end{theorem}

\emph{Transducers.} A deterministic finite-state transducer $\mathcal{B}$ reads a word over an input alphabet $\Sigma_{\mathrm{in}}$ and, at each step, changes its state and emits a finite (possibly empty) word over an output alphabet $\Sigma_{\mathrm{out}}$. We write $\mathcal{B}(w)$ for the concatenation of the emitted words.

\begin{lemma}[{\cite[Lemma~6]{NO25}, \cite[Lemma~3.6]{BKNOVW24}}]\label{lem:transducer}
For every $w\in\Sigma^\omega$ and every deterministic finite-state transducer $\mathcal{B}$ such that $\mathcal{B}(w)$ is infinite, the problem $\Acc_{\mathcal{B}(w)}$ reduces to $\Acc_w$.
\end{lemma}

\subsection{The effective Subspace theorem}\label{ss:subspace}

Schmidt's Subspace theorem~\cite{Schmidt72}, extended to finitely many places by Schlickewei~\cite{Schlickewei77}, says that the solutions $x$ of an inequality as in Theorem~\ref{thm:subspace} below lie in finitely many proper linear subspaces of $K^s$; its quantitative forms bound the number of these subspaces but not their heights. We use the following effective version, in the form stated in the companion paper~\cite[Theorem~2.1]{AB}. It is the statement of~\cite{Alp} discussed in Section~\ref{sec:intro}; \cite[Appendix~B]{AB} reproduces the Lean text and relates it to Mathlib. It is the only statement of~\cite{Alp} on which our proofs rest: it enters through the effective $S$-unit theorem~\cite[Theorem~3.1]{AB}, proved there from it, and through Theorem~\ref{thm:growth}. For at most three dominant roots our proofs do not use it (Proposition~\ref{prop:classical}). For places, heights, the quantity $\Pi(L,T,f_I,f_F;x)$ and frames we use the notation of~\cite[Section~2.3]{AB}, and for $s,{s'},d,t\in\N$ we put
\[
\SB(s,{s'},d,t):=2^{(16(s+{s'}+1))^{3s+70}(d+1)^7(t+1)^6(\lfloor\log_2((d+1)(t+1))\rfloor+1)^7}.
\]

\begin{theorem}[{\cite[Theorem~2.1]{AB}, from~\cite[\texttt{EffectiveSubspace.lean}]{Alp}}]\label{thm:subspace}
Let $s\ge2$ and ${s'},t\in\N$, let $K$ be a number field of degree $d$, let $L=(L_1,\dots,L_{s'})$ be linear forms with $L_j\in K^s$, let $T\subset M_K^0$ be finite, and let $(f_I,f_F)$ be a frame for $(L,T)$. For every $x\in K^s\setminus\{0\}$ satisfying
\[
\Pi(L,T,f_I,f_F;x)\le\exp\Big(-\Big(s+\frac{1}{t+1}\Big)\,d\,h(x)\Big)
\]
and
\[
h(x)>\SB(s,{s'},d,t)\cdot\Big(1+h(L)+\log|\disc(K)|+\sum_{v\in T}\log N(\mathfrak{p}_v)\Big),
\]
there exists $y\in K^s\setminus\{0\}$ such that $y\cdot x=0$ and
\[
h(y)\le4^s(s+1)^2\big(1+h(L)\big).
\]
\end{theorem}

Here $s$ is the dimension and $s'$ the number of linear forms; \cite[Theorem~2.1]{AB} calls them $r$ and $R$, but in this paper $r$ is the number of dominant roots and $R$ their common modulus.

Informally, a frame selects, at each archimedean place $w$ and each $v\in T$, $s$ linearly independent forms among $L_1,\dots,L_{s'}$, and $\Pi$ is the product over these places of the normalized values $|L_{f(v,i)}\cdot x|_v/\|x\|_v$ of the selected forms (with the exponent $n_w$ at archimedean places). For the coordinate forms and a vector $x$ of $T$-units, the product formula gives exactly $\Pi=\exp(-s\,d\,h(x))$. The first hypothesis asks for the extra factor $\exp(-d\,h(x)/(t+1))$ beyond this. The conclusion says that every such $x$ of large height lies in a hyperplane $y^\perp$ of explicitly bounded height.

\section{Growth, order and residues}\label{sec:growth}

This section collects what Sections~\ref{sec:neverzero} and~\ref{sec:zero} use about the growth of $u$: a lower bound for $\log R$, an effective bound for the zeros of exponential sums in the roots of $\chi_u$ (Lemma~\ref{lem:zero}), effective growth and separation (Theorem~\ref{thm:growth}), and the comparison of $u$ with its dominant part (Lemma~\ref{lem:order}); for $r\le3$, the end of the section gives Theorem~\ref{thm:growth} by a classical route (Lemma~\ref{lem:oneangle}, Proposition~\ref{prop:classical}). We state and prove these results only for simple non-degenerate LRS, the only case used in this paper.

We use the notation of~\cite[Section~2.3]{AB} for places, heights and frames: $M_K^\infty$ and $M_K^0$ are the archimedean and finite places of $K$, $n_w\in\{1,2\}$ the local degree at $w\in M_K^\infty$, $h$ the absolute logarithmic Weil height (projective on vectors), and $\Pi(L,T,f_I,f_F;x)$ the quantity attached to linear forms $L$, a finite set $T\subset M_K^0$ and a frame $(f_I,f_F)$. We write $w_0$ for the archimedean place given by the inclusion $K\subset\C$, so that $|x|_{w_0}=|x|$, and $d:=[K:\Q]\le k!$.

\begin{lemma}[Lower bound for $\log R$]\label{lem:logR}
Let $u$ satisfy~\eqref{eq:rec} with height $H$ and $R>1$. If $k=1$, then $\log R\ge\log2$. If $k\ge2$, then $\log R\ge\frac14(2(H+1)^2)^{-k^2}>0$.
\end{lemma}

\begin{proof}
If $k=1$, then $|\lambda_1|=|a_0|\ge2$. If $k\ge2$, let $j^*$ satisfy $|\lambda_{j^*}|=R$. Then $|\lambda_{j^*}|^2-1=\lambda_{j^*}\overline{\lambda}_{j^*}-1\ne0$ is a nonzero algebraic integer of degree at most $k^2$ whose Galois conjugates are bounded in absolute value by $(1+H)^2+1\le2(H+1)^2$ (Cauchy's root bound gives $|\lambda_j|\le1+H$). Taking the product over all conjugates gives $|\lambda_{j^*}|^2-1\ge(2(H+1)^2)^{-k^2}$, and hence, since $\log(1+x)\ge\min(x,1)/2$ for $x>0$, $\log R=\frac12\log(1+(|\lambda_{j^*}|^2-1))\ge\frac14(2(H+1)^2)^{-k^2}>0$.
\end{proof}

We fix an explicit rational number $\lambda_R$ with $0<\lambda_R\le\log R$, obtained from Lemma~\ref{lem:logR}.

For a number field $K$ of degree $d$, Voutier's theorem~\cite{Voutier96} gives $\deg(\alpha)\,h(\alpha)\ge2/(\log(3\deg\alpha))^3$ for every algebraic number $\alpha$ of degree at least~$2$ that is not a root of unity, and $h(\alpha)\ge\log2$ for $\alpha\in\Q^\times\setminus\{\pm1\}$. Hence
\begin{equation}\label{eq:voutier}
h(\alpha)\ge\delta_0(d):=\frac1{4d(\log(3d))^3}>0\qquad\text{for every }\alpha\in K^\times\text{ that is not a root of unity.}
\end{equation}

\begin{lemma}[Effective zero bound]\label{lem:zero}
Let $\lambda_1,\dots,\lambda_k\in K^\times$ be the roots of $\chi_u$, and let $c_1,\dots,c_k\in K$, not all zero, with $h(c_j)\le H'$ whenever $c_j\ne0$. There is an explicitly computable integer $N_{\mathrm{zero}}(H')$, depending on $u$ and $H'$, such that
\[
\sum_{j=1}^kc_j\lambda_j^n\ne0\qquad\text{for every }n>N_{\mathrm{zero}}(H').
\]
\end{lemma}

\begin{proof}
Let $S\subset M_K^0$ be the finite set of finite places $v$ with $|\lambda_j|_v\ne1$ for some $j$. Then $\lambda_j^n\in\mathcal{O}_{K,S}^\times$ for every $j$ and every $n\ge0$. Let $I:=\{j:\ c_j\ne0\}$, which is non-empty, and suppose that $\sum_{j\in I}c_j\lambda_j^n=0$ for some $n\ge0$. Each term is nonzero, so $|I|\ge2$. Choose $J\subseteq I$ minimal with respect to inclusion among the non-empty subsets with $\sum_{j\in J}c_j\lambda_j^n=0$. Then $|J|\ge2$, and $(\lambda_j^n)_{j\in J}$ is a solution in $S$-units of the equation $\sum_{j\in J}c_jx_j=0$ with no proper non-empty vanishing subsum. By the effective $S$-unit theorem~\cite[Theorem~3.1]{AB}, which bounds the height of every such solution with $m$ terms and nonzero coefficients of height at most $H'$ by an explicit constant $B_{\mathrm{unit}}(m,d,\log|\disc(K)|,\Sigma_S,H')$, where $\Sigma_S:=\sum_{v\in S}\log N(\mathfrak{p}_v)$,
\[
h\big((\lambda_j^n)_{j\in J}\big)\le B:=\max_{2\le m\le k}B_{\mathrm{unit}}\big(m,d,\log|\disc(K)|,\Sigma_S,H'\big).
\]
Fix $i\ne j$ in $J$. Deleting coordinates does not increase the projective height, so
\[
n\,h(\lambda_i/\lambda_j)=h\big((\lambda_i/\lambda_j)^n\big)=h(\lambda_i^n,\lambda_j^n)\le B.
\]
Since $u$ is non-degenerate, $\lambda_i/\lambda_j$ is not a root of unity, and~\eqref{eq:voutier} gives $n\le B/\delta_0(d)$. So $N_{\mathrm{zero}}(H'):=\lfloor B/\delta_0(d)\rfloor$ has the stated property.
\end{proof}

With $c_j=\alpha_j$, Lemma~\ref{lem:zero}, which rests on Theorem~\ref{thm:subspace} through~\cite[Theorem~3.1]{AB}, bounds the zeros of $u$ effectively; this gives the decidability of the Skolem Problem for non-degenerate simple recurrences, a special case of what~\cite{Alp} states for all integer recurrences.

\begin{theorem}[Effective growth and separation]\label{thm:growth}
Let $u$ be a non-degenerate simple integer LRS satisfying~\eqref{eq:rec} with height $H$, with dominant modulus $R>1$ and dominant part $v_n$, and let $\varepsilon=\frac1{t+1}$ with $t\in\N$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{(Growth.)} There is an explicitly computable threshold $N_{\mathrm{grow}}(u,t)$ such that for all $n\ge N_{\mathrm{grow}}(u,t)$,
\begin{equation}\label{eq:growth}
|u_n|\ge R^{(1-\varepsilon)n}\qquad\text{and}\qquad|v_n|\ge R^{(1-\varepsilon)n}.
\end{equation}
\item \emph{(Separation.)} There is an explicitly computable threshold $N_{\mathrm{sep}}(u,t)$ such that for all integers $n_1>n_2\ge0$ with $n_1\ge N_{\mathrm{sep}}(u,t)$,
\begin{equation}\label{eq:separation}
|u_{n_1}-u_{n_2}|\ge R^{(1-\varepsilon)n_1}\qquad\text{and}\qquad|v_{n_1}-v_{n_2}|\ge R^{(1-\varepsilon)n_1}.
\end{equation}
\end{enumerate}
\end{theorem}

For $r\le3$, Proposition~\ref{prop:classical} below gives the same conclusions without Theorem~\ref{thm:subspace}; hence Corollary~\ref{cor:sign} and Lemma~\ref{lem:order}, which use only these conclusions, also hold for $r\le3$ without it.

Since~\eqref{eq:growth} and~\eqref{eq:separation} for a given $\varepsilon$ imply them for every larger $\varepsilon$, for every rational $\varepsilon\in(0,1)$ we obtain computable thresholds $N_{\mathrm{gr}}(\varepsilon)$ and $N_{\mathrm{sep}}(\varepsilon)$ (take the least $t$ with $\frac1{t+1}\le\varepsilon$) such that
\begin{align*}
|u_n|,\ |v_n|&\ge R^{(1-\varepsilon)n}&&(n\ge N_{\mathrm{gr}}(\varepsilon)),\\
|u_{n_1}-u_{n_2}|,\ |v_{n_1}-v_{n_2}|&\ge R^{(1-\varepsilon)\max(n_1,n_2)}&&(n_1\ne n_2,\ \max(n_1,n_2)\ge N_{\mathrm{sep}}(\varepsilon)).
\end{align*}

\begin{proof}[Proof of Theorem~\ref{thm:growth}\textup{(1)}]
If $k=1$, then $u_n=v_n=\alpha_1\lambda_1^n$ with $|\lambda_1|=R>1$ and $\alpha_1\ne0$, and $|u_n|=|\alpha_1|R^n\ge R^{(1-\varepsilon)n}$ for all explicitly large $n$.

Suppose that $k\ge2$. Let $T\subset M_K^0$ be the finite set of finite places $v$ at which some $\alpha_j$ or some $\lambda_j$ satisfies $|\cdot|_v\ne1$, and consider
\[
x(n):=(\alpha_1\lambda_1^n,\dots,\alpha_k\lambda_k^n)\in K^k\setminus\{0\}.
\]

\smallskip\noindent\emph{Step 1 (Places outside $T$).} For $v\notin T$ we have $|\alpha_j\lambda_j^n|_v=1$ for every $j$, so $\|x(n)\|_v=1$. By the product formula, $\prod_{j=1}^k\big(\prod_{w\in M_K^\infty}|x_j(n)|_w^{n_w}\prod_{v\in T}|x_j(n)|_v\big)=1$.

\smallskip\noindent\emph{Step 2 (Heights).} Put $H_c:=\sum_{j=1}^kh(\alpha_j)$ and $H_\lambda:=\sum_{j=1}^kh(\lambda_j)$; then $h(x(n))\le H_c+nH_\lambda$. For a lower bound, choose $j_1\ne j_2$. By non-degeneracy $\lambda_{j_1}/\lambda_{j_2}$ is not a root of unity, so $h(\lambda_{j_1}/\lambda_{j_2})\ge\delta_0(d)$ by~\eqref{eq:voutier}, whence
\[
h(x(n))\ge\delta_0(d)\,n-h(\alpha_{j_1}/\alpha_{j_2}).
\]

\smallskip\noindent\emph{Step 3 (The Subspace statement).} Suppose that $|u_n|<R^{(1-\varepsilon)n}$. Take the coordinate forms $L_1,\dots,L_k$ and $L_{k+1}(X):=\sum_{j=1}^kX_j$, so that $h(L)=0$, with the standard frame, which selects the coordinate forms $L_1,\dots,L_k$, at every place except $w_0$, where a coordinate of maximal absolute value is replaced by $L_{k+1}$ (these forms are independent, since $L_{k+1}$ involves the replaced coordinate; the frame depends on $n$, but Theorem~\ref{thm:subspace} holds for every frame, and neither its threshold nor its bound for $h(y)$ depends on the frame, so we apply it with this one). Since $\|x(n)\|_{w_0}\ge \alpha_{\min}R^n$, where $\alpha_{\min}:=\min_j|\alpha_j|>0$, and $n_{w_0}\in\{1,2\}$, Step~1 gives
\[
\Pi(L,T,f_I,f_F;x(n))\le\max(1,\alpha_{\min}^{-2})\,R^{-\varepsilon n}\exp(-k\,d\,h(x(n))).
\]
Set $t_0:=\big\lceil\frac{2dH_\lambda}{\varepsilon\lambda_R}\big\rceil$; a smaller $\lambda_R$ only enlarges $t_0$, which weakens the hypothesis of Theorem~\ref{thm:subspace}. By Step~2, both hypotheses of Theorem~\ref{thm:subspace} (in dimension $k$, with $k+1$ linear forms and $t=t_0$) hold for all $n\ge N_a(u,t)$, for an explicit $N_a(u,t)$. It produces $y\in K^k\setminus\{0\}$ with $h(y)\le B_y:=4^k(k+1)^2$ and
\[
w_y(n):=\sum_{j=1}^ky_j\alpha_j\lambda_j^n=0.
\]
Since $y$ is a projective solution, we normalize a nonzero coordinate of $y$ to $1$; then $h(y_j)\le h(y)\le B_y$ for every $j$, so every coefficient $y_j\alpha_j$ has height at most $B_y+H_c$, and not all of them vanish. Lemma~\ref{lem:zero} gives $n\le N_{\mathrm{zero}}(B_y+H_c)$. Thus $|u_n|\ge R^{(1-\varepsilon)n}$ for all $n\ge N_{\mathrm{grow}}$, with $N_{\mathrm{grow}}:=\max(N_a,N_{\mathrm{zero}}(B_y+H_c)+1)$.

\smallskip\noindent\emph{Step 4 (The dominant part).} Let $\rho:=\max(\{1/2\}\cup\{|\lambda_j|:\ |\lambda_j|<R\})<R$ and $\eta:=1-\frac{\log\max(1,\rho)}{\log R}>0$. Then $|u_n-v_n|\le C_1\max(1,\rho)^n$ for an explicit $C_1$. Applying the bound for $u_n$ with a parameter $\frac1{t'+1}\le\min(\varepsilon,\eta)/2$ gives $|v_n|\ge|u_n|-C_1\max(1,\rho)^n\ge R^{(1-\varepsilon)n}$ for all explicitly large $n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:growth}\textup{(2)}]
The dominant roots $\lambda_1,\dots,\lambda_r$ are simple. Let $\rho:=\max(\{1/2\}\cup\{|\lambda_j|:\ j>r\})<R$, $\eta:=1-\frac{\log\max(1,\rho)}{\log R}>0$ and $\varepsilon':=\min(\varepsilon,\eta/4)$. Suppose that $n_1>n_2\ge0$ satisfy $|u_{n_1}-u_{n_2}|<R^{(1-\varepsilon')n_1}$ (or $|v_{n_1}-v_{n_2}|<R^{(1-\varepsilon')n_1}$).

\smallskip\noindent\emph{Step 1 (Distant $n_2$ and non-dominant terms).} Part~(1), applied with a parameter at most $\varepsilon'/4$, gives $|u_{n_1}|,|v_{n_1}|\ge R^{(1-\varepsilon'/4)n_1}$ for $n_1\ge N_{\mathrm{grow}}$, while $|u_{n_2}|,|v_{n_2}|\le C_0R^{n_2}$. This forces $n_2\ge(1-\frac{\varepsilon'}2)n_1$ for $n_1\ge N_b$, for an explicit $N_b$. Moreover, the non-dominant terms of $u_{n_1}$ and $u_{n_2}$ total at most $C_1\max(1,\rho)^{n_1}\le R^{(1-3\varepsilon')n_1}$ for $n_1\ge N_c$, so in both cases the dominant difference
\[
W(n_1,n_2):=v_{n_1}-v_{n_2}=\sum_{j=1}^r\alpha_j\lambda_j^{n_1}-\sum_{j=1}^r\alpha_j\lambda_j^{n_2}
\]
satisfies $|W(n_1,n_2)|<2R^{(1-\varepsilon')n_1}$.

\smallskip\noindent\emph{Step 2 (A bound for the gap $n_1-n_2$).} If $r=1$, the sole dominant root is real, $\lambda_1=\pm R$ (a non-real dominant root would come with its complex conjugate, which is also dominant). By the reverse triangle inequality, $|W(n_1,n_2)|=|\alpha_1|\cdot|\lambda_1^{n_1}-\lambda_1^{n_2}|\ge|\alpha_1|(R^{n_1}-R^{n_2})\ge|\alpha_1|(1-R^{-1})R^{n_1}>2R^{(1-\varepsilon')n_1}$ for large $n_1$, for both signs of $\lambda_1$; this is a contradiction.

Suppose that $r\ge2$. Let $T\subset M_K^0$ be the finite set of finite places at which some $\alpha_j$ or $\lambda_j$ ($j\le r$) has absolute value different from $1$, and form the vector of $T$-units
\[
z:=\big((\alpha_i\lambda_i^{n_1})_{i\le r},\ (-\alpha_j\lambda_j^{n_2})_{j\le r}\big)\in(\mathcal{O}_{K,T}^\times)^{2r}\subset K^{2r}\setminus\{0\}.
\]
Then $\|z\|_v=1$ for all $v\notin T$, $\|z\|_{w_0}\ge \alpha_{\min}R^{n_1}$, $h(z)\le2H_c+2n_1H_\lambda$ with $H_c,H_\lambda$ as in the proof of part~(1), and choosing distinct $i_0,i_1\le r$ gives $h(z)\ge\delta_0(d)\,n_1-h(\alpha_{i_1}/\alpha_{i_0})$. Taking the coordinate projections $L_1,\dots,L_{2r}$ and $L_{2r+1}(X):=\sum_{\nu=1}^{2r}X_\nu$ (so that again $h(L)=0$), with standard frames except at $w_0$ (as in part~(1)), gives
\[
\Pi(L,T,f_I,f_F;z)\le\max(2,2\alpha_{\min}^{-1})^2\,R^{-\varepsilon'n_1}\exp(-2r\,d\,h(z)).
\]
With $t_0:=\big\lceil\frac{4dH_\lambda}{\varepsilon'\lambda_R}\big\rceil$, Theorem~\ref{thm:subspace}, in dimension $2r$ with $2r+1$ linear forms, applies for all $n_1\ge N_d(u,t)$ and produces $y=(y^{(1)},y^{(2)})\in K^{2r}\setminus\{0\}$ with $h(y)\le B_y:=4^{2r}(2r+1)^2$ and $y\cdot z=0$. Normalizing a nonzero coordinate of $y$ to $1$ gives $h(y_\nu)\le B_y$ for every coordinate, so every coefficient $y_i^{(1)}\alpha_i$, $y_j^{(2)}\alpha_j$ below has height at most $B_y+H_c$. Choose a minimal non-empty vanishing subsum $J=J_1\sqcup J_2\subseteq\supp(y)$ of $y\cdot z=0$, where $J_1$ indexes the first $r$ coordinates and $J_2$ the last $r$; then $|J|\ge2$, since every coordinate of $z$ is nonzero.
\begin{itemize}
\item If $J_2=\emptyset$, then $\sum_{i\in J_1}y_i^{(1)}\alpha_i\lambda_i^{n_1}=0$, so $n_1\le N_{\mathrm{zero}}(B_y+H_c)$ by Lemma~\ref{lem:zero}.
\item If $J_1=\emptyset$, then $\sum_{j\in J_2}y_j^{(2)}\alpha_j\lambda_j^{n_2}=0$, so $n_2\le N_{\mathrm{zero}}(B_y+H_c)$ and, by Step~1, $n_1\le2N_{\mathrm{zero}}(B_y+H_c)$.
\item If $J_1\ne\emptyset$ and $J_2\ne\emptyset$, then
\[
\sum_{i\in J_1}(y_i^{(1)}\alpha_i)\lambda_i^{n_1}-\sum_{j\in J_2}(y_j^{(2)}\alpha_j)\lambda_j^{n_2}=0
\]
is an $S$-unit equation, with $S=T$, without proper vanishing subsum. Pick $i_0\in J_1$ and $j_0\in J_2$. The effective $S$-unit theorem~\cite[Theorem~3.1]{AB} gives $h(\lambda_{i_0}^{n_1}/\lambda_{j_0}^{n_2})\le B_{\mathrm{unit}}$, where $B_{\mathrm{unit}}$ is the maximum over $2\le m\le2r$ of the bound of~\cite[Theorem~3.1]{AB} with $m$ terms, coefficient heights at most $B_y+H_c$, and the set $T$. Hence, by Liouville's inequality~\cite[Section~2.3]{AB},
\[
R^{n_1-n_2}=\Big|\frac{\lambda_{i_0}^{n_1}}{\lambda_{j_0}^{n_2}}\Big|\le\exp(d\,B_{\mathrm{unit}})
\quad\Longrightarrow\quad1\le n_1-n_2\le D_{\max}:=\Big\lfloor\frac{d\,B_{\mathrm{unit}}}{\lambda_R}\Big\rfloor.
\]
\end{itemize}

\smallskip\noindent\emph{Step 3 (Fixed gaps).} For each $d_0\in\{1,\dots,D_{\max}\}$, the sequence $w_{d_0}(n_2):=u_{n_2+d_0}-u_{n_2}$ is a non-degenerate simple integer LRS satisfying the recurrence~\eqref{eq:rec}, with dominant modulus exactly $R>1$ (since $\alpha_j(\lambda_j^{d_0}-1)\ne0$ for $|\lambda_j|=R>1$) and dominant part $v_{n_2+d_0}-v_{n_2}$. Applying part~(1) to each $w_{d_0}$ with $\varepsilon/2$ yields both inequalities in~\eqref{eq:separation} for all $n_1\ge\max_{1\le d_0\le D_{\max}}N_{\mathrm{grow}}(w_{d_0})+\frac{2D_{\max}}\varepsilon+D_{\max}$.

Since $\varepsilon'\le\varepsilon$, Steps~1--3 together prove~\eqref{eq:separation} for all $n_1$ beyond the maximum of the thresholds above.
\end{proof}

\begin{corollary}[Sign agreement]\label{cor:sign}
Let $u$ be a non-degenerate simple integer LRS with $R>1$. There is a computable $N_1$ such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $0<u_nv_n$ for all $n\ge N_1$; in particular $u_n\ne0$, $v_n\ne0$ and $\sgn(u_n)=\sgn(v_n)$;
\item $\sgn(u_{n_1}-u_{n_2})=\sgn(v_{n_1}-v_{n_2})\ne0$ for all $n_1>n_2\ge N_1$.
\end{enumerate}
\end{corollary}

\begin{proof}
Choose a rational $\varepsilon_0\in(0,1)$ with $R_1<R^{1-\varepsilon_0}$; it is computable, since $R_1$ and $R$ are algebraic. Compute $N_1\ge\max(N_{\mathrm{gr}}(\varepsilon_0),N_{\mathrm{sep}}(\varepsilon_0))$ such that $2C_rR_1^n<R^{(1-\varepsilon_0)n}$ for all $n\ge N_1$. For $n\ge N_1$, Theorem~\ref{thm:growth}(1) gives $|r_n|\le C_rR_1^n<R^{(1-\varepsilon_0)n}\le|v_n|$, so $u_n=v_n+r_n$ is nonzero with the sign of $v_n$. For $n_1>n_2\ge N_1$, Theorem~\ref{thm:growth}(2) gives $|r_{n_1}-r_{n_2}|\le2C_rR_1^{n_1}<R^{(1-\varepsilon_0)n_1}\le|v_{n_1}-v_{n_2}|$, since $R_1\ge1$; so $u_{n_1}-u_{n_2}$ is nonzero with the sign of $v_{n_1}-v_{n_2}$.
\end{proof}

\begin{lemma}[Order, sparsity and residues]\label{lem:order}
Let $u$ be a non-degenerate simple integer LRS with $R>1$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item There is a computable $N_{\mathrm{ord}}\in\N$ such that for all $n_1,n_2\ge N_{\mathrm{ord}}$ we have $u_{n_1}<u_{n_2}\iff v_{n_1}<v_{n_2}$, and $n_1\ne n_2$ implies $u_{n_1}\ne u_{n_2}$ and $v_{n_1}\ne v_{n_2}$.
\item $P_u$ is recursive and effectively sparse. It is effectively finite if $\Apos=\Azero=\emptyset$, and infinite otherwise.
\item When $P_u$ is infinite, for every $M\ge2$ the residue sequence $\langle p_m\bmod M\rangle_{m=0}^\infty$ is computable, and both
\[
S_M:=\big\{s\in\{0,\dots,M-1\}:\ p_m\equiv s\pmod M\text{ for infinitely many }m\big\}
\]
and the least threshold $N_M\in\N$ with $(p_m\bmod M)\in S_M$ for all $m\ge N_M$ are effectively computable (once some threshold is known, the least one follows by a finite backward scan).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) This is Corollary~\ref{cor:sign}(2), with $N_{\mathrm{ord}}:=N_1$.

(2) Taking $\varepsilon=1/3$ in Theorem~\ref{thm:growth} gives $|u_n|\ge R^{\frac23n}$ for $n\ge N_{\mathrm{gr}}(1/3)$ and $|u_{n_1}-u_{n_2}|\ge R^{\frac23\max(n_1,n_2)}$ for $n_1\ne n_2$ with $\max(n_1,n_2)\ge N_{\mathrm{sep}}(1/3)$. Given $x\in\N$, computing $N(x)\ge N_{\mathrm{gr}}(1/3)$ with $R^{\frac23N(x)}>x$ decides $x\in P_u\iff x\in\{u_0,\dots,u_{N(x)-1}\}$, so $P_u$ is recursive. Given a gap $G\ge1$, computing $N'(G)\ge N_{\mathrm{sep}}(1/3)$ with $R^{\frac23N'(G)}>G$ and enumerating $P_u\cap[0,\max_{0\le n<N'(G)}|u_n|+G+1]$ yields a computable $M_0$ with $p_{m+1}-p_m>G$ for all $m\ge M_0$; this is effective sparsity.
\begin{itemize}
\item If $\Apos=\Azero=\emptyset$, then $v_n\le0$ for all $n\ge0$. Since $0<u_nv_n$ for all $n\ge N_1$ (Corollary~\ref{cor:sign}), we obtain $v_n<0$ and $u_n<0$ for all $n\ge N_1$, so $P_u\subseteq\{u_0,\dots,u_{N_1-1}\}$ is effectively finite.
\item If $a\in\Apos\cup\Azero$, then $\{z\in\T^D:\ F_a(z)>0\}$ is a nonempty open set. Since $m\mapsto(q_0m+a)\thetat=m\theta+a\thetat$ is dense in $\T^D$, we have $v_{q_0m+a}>0$ for infinitely many $m$, whence Corollary~\ref{cor:sign} gives $u_{q_0m+a}>0$ for infinitely many $m$; and $|u_n|\to\infty$ ensures that $P_u$ is infinite.
\end{itemize}

(3) For $M\ge2$, compute the preperiod $P_M$ and the period $T_M$ of the eventually periodic sequence $\langle u_n\bmod M\rangle$, and set $T:=\lcm(T_M,q_0)$. Let $t\in\{0,\dots,T-1\}$. If $t\bmod q_0\in\Aneg$, then $u_n<0$ for all $n\ge N_1$ with $n\equiv t\pmod T$. If $t\bmod q_0\in\Apos\cup\Azero$, then $(kT+t)\thetat=k\frac T{q_0}\theta+t\thetat$; the element $\frac T{q_0}\theta$ still generates a dense subgroup of $\T^D$, because $1,\frac T{q_0}\frac{\theta_1}{2\pi},\dots,\frac T{q_0}\frac{\theta_D}{2\pi}$ are still linearly independent over $\Q$. So $\{(kT+t)\thetat:\ k\ge0\}$ is dense in $\T^D$, which gives $u_{kT+t}>0$ for infinitely many $k$. All of these with $kT+t\ge P_M$ share the residue $u_{n_t}\bmod M$, where $n_t$ denotes any index $n\ge P_M$ with $n\equiv t\pmod T$. Thus
\[
S_M=\big\{u_{n_t}\bmod M:\ 0\le t<T,\ t\bmod q_0\in\Apos\cup\Azero\big\}
\]
is computable. Set $N_{\mathrm{idx}}:=\max(P_M,N_1)$. Computing the least $N_M$ with $p_{N_M}>\max_{0\le n<N_{\mathrm{idx}}}u_n$ ensures that $(p_m\bmod M)\in S_M$ for all $m\ge N_M$.
\end{proof}

\subsection*{At most three dominant roots: a classical route}

When $r\le3$, the conclusions of Theorem~\ref{thm:growth} can be obtained from Matveev's lower bound for linear forms in logarithms and Liouville's inequality, as Nieuwveld and Ouaknine do for $r=2$ via~\cite{MST84}; this route uses no statement of~\cite{Alp}. The growth part is classical: for $r\le3$ it goes back to Mignotte, Shorey and Tijdeman~\cite{MST84} and Vereshchagin~\cite{Ver85} (see~\cite[Lemma~7]{Vahanwala26}), and for $r=2$~\cite{MST84} also gives separation~\cite[Theorem~12]{NO25}. We include a self-contained proof of both parts. We use Matveev's theorem~\cite{Matveev00} in the following form. Let $\xi_1,\dots,\xi_M\in\C^\times$ be algebraic, let $\mathbb{L}$ be a number field of degree $D_{\mathbb{L}}$ containing them, fix determinations $\log\xi_j$, and let $b_1,\dots,b_M\in\Z$ with $|b_j|\le B$, $B\ge2$. If $\Lambda:=\sum_jb_j\log\xi_j\ne0$, then
\begin{equation}\label{eq:matveev}
\log|\Lambda|>-C(M,D_{\mathbb{L}})\,\log B\,\prod_{j=1}^Mh'(\xi_j),\qquad h'(\xi):=\max\big(D_{\mathbb{L}}h(\xi),|\log\xi|,0.16\big),
\end{equation}
with an explicit $C(M,D_{\mathbb{L}})$; Matveev's bound has $\log(eB)$ in place of $\log B$, and $\log(eB)\le3\log B$ for $B\ge2$. Below, $M=3$ and $D_{\mathbb{L}}$ is bounded independently of all varying data, so $C(M,D_{\mathbb{L}})$ is one fixed explicit constant; only one of the three heights $h'(\xi_j)$ varies, and it does so linearly in the heights of the data.

\begin{lemma}[One angle]\label{lem:oneangle}
Let $\zeta\in S^1$ be algebraic and not a root of unity, and let $D_{K'}\in\N$. There are effective $c_A,C_A>0$, depending only on $\zeta$ and $D_{K'}$, with the following property. Let $\eta\in S^1$ and $t\in\R$ be algebraic, with $[\Q(\zeta,\eta,t,i):\Q]\le D_{K'}$, and put $\mathcal{H}:=1+h(\eta)+h(t)$. Then for every integer $n\ge\max(2,c_A\mathcal{H})$,
\[
\big|\operatorname{Re}(\eta\zeta^n)-t\big|\ge\exp(-C_A\,\mathcal{H}\log n).
\]
\end{lemma}

\begin{proof}
There are two cases. If $|t|>1$, then $|\operatorname{Re}(\eta\zeta^n)-t|\ge\min(|t-1|,|t+1|)$, and Liouville's inequality $\log|\beta|\ge-[\Q(\beta):\Q]\,h(\beta)$ for algebraic $\beta\ne0$ (see~\cite{BG06}), applied to $\beta=t\mp1$, gives the bound $\exp(-D_{K'}(h(t)+\log2))$, which is of the stated form. If $|t|\le1$ (this includes the tangent case $t=\pm1$, where the two factors below coincide and the bound is squared), let $\omega:=t+i\sqrt{1-t^2}$, so that $|\omega|=1$, $t=\operatorname{Re}\omega$ and $[\Q(\zeta,\eta,\omega):\Q]\le2D_{K'}$. Moreover $h(\omega)\le h(t)+\log2$. Indeed, $\omega$ and $1/\omega$ are the roots of $X^2-2tX+1$, so at every place $v$ the larger of $|\omega|_v,|1/\omega|_v$ is at most $\max(1,|t|_v)$ if $v$ is finite and at most $(1+\sqrt2)\max(1,|t|_v)$ if $v$ is archimedean. Since $\max(1,x)\max(1,x^{-1})=\max(x,x^{-1})$ for $x>0$, summing over the places gives $2h(\omega)=h(\omega)+h(1/\omega)\le h(t)+\log(1+\sqrt2)$. For $z,w\in S^1$ one has $\operatorname{Re}z-\operatorname{Re}w=\frac12|z\bar w-1|\,|zw-1|$ up to sign, since $\cos x-\cos y=-2\sin\frac{x-y}2\sin\frac{x+y}2$ and $|e^{is}-1|=2|\sin\frac s2|$. With $z:=\eta\zeta^n$ and $w:=\omega$,
\[
\big|\operatorname{Re}(\eta\zeta^n)-t\big|=\tfrac12\,\big|\eta\bar\omega\,\zeta^n-1\big|\,\big|\eta\omega\,\zeta^n-1\big|.
\]
Let $\xi\in\{\eta\bar\omega,\eta\omega\}$; then $h(\xi)\le h(\eta)+h(\omega)\le \mathcal{H}+\log2$. If $\xi\zeta^n=1$, then $nh(\zeta)=h(\xi)$, so $n\le(\mathcal{H}+\log2)/h(\zeta)$, which is excluded by $n\ge c_A\mathcal{H}$ for a suitable effective $c_A$ (here $h(\zeta)>0$ as $\zeta$ is not a root of unity, and a positive lower bound for it is computable). Otherwise let $\Lambda:=n\log\zeta+\log\xi+2\pi i k$, with principal logarithms and $k\in\Z$ chosen so that $|\operatorname{Im}\Lambda|\le\pi$; then $|k|\le n+1$, $\Lambda\ne0$, and $|\xi\zeta^n-1|=|e^{\Lambda}-1|\ge\frac2\pi|\Lambda|$. Applying~\eqref{eq:matveev} with $M=3$, $(\xi_1,\xi_2,\xi_3)=(\zeta,\xi,-1)$, $\log(-1)=i\pi$, $B=2n+2$ and $D_{\mathbb{L}}\le2D_{K'}$, where $h'(\zeta)$ and $h'(-1)$ are fixed and $h'(\xi)\le2D_{K'}(\mathcal{H}+\log2)+\pi$, gives $|\Lambda|\ge\exp(-C'\mathcal{H}\log n)$, with $C'$ depending only on $\zeta$ and $D_{K'}$. Taking the product of the two factors proves the lemma.
\end{proof}

\begin{proposition}[Classical growth and separation]\label{prop:classical}
Let $u$ be a non-degenerate simple integer LRS with $R>1$ and $r\le3$ dominant roots. Then the conclusions of Theorem~\ref{thm:growth} hold, with explicit thresholds computed from $u$ and $t$ by Lemma~\ref{lem:oneangle} and Liouville's inequality, without using Theorem~\ref{thm:subspace}.
\end{proposition}

\begin{proof}
\emph{Normal form.} Non-real dominant roots come in complex-conjugate pairs, and two real dominant roots $\pm R$ would have ratio $-1$, which non-degeneracy excludes. So either $r=1$ and $v_n=\alpha_1(\sigma R)^n$ with $\sigma\in\{1,-1\}$, or $r\in\{2,3\}$ and the dominant roots are $R\zeta^{\pm1}$, where $\zeta=e^{i\theta_0}\in S^1$ is algebraic and not a root of unity, together with $\sigma R$ when $r=3$. In every case
\begin{equation}\label{eq:Gform}
v_n=R^n\,G(n),\qquad G(n):=A\sigma^n+2\operatorname{Re}(B\zeta^n),
\end{equation}
with algebraic $A\in\R$, $B\in\C$, where $B=0$ if $r=1$, $A=0$ if $r=2$, and $A,B\ne0$ if $r=3$. Put $K':=K(i,R)$; here $R=\sqrt{\lambda_1\overline{\lambda_1}}$ is algebraic, and $K$ is closed under complex conjugation, being the splitting field of $\chi_u\in\Z[X]$. Then $\zeta,\sigma,R,A,B\in K'$, and $R\zeta$ and $\sigma R$ are dominant roots, so they lie in $K$. Put $D_{K'}:=2[K':\Q]$. If $r=1$, then $|v_n|=|\alpha_1|R^n$ and $|v_{n_1}-v_{n_2}|\ge|\alpha_1|(1-R^{-1})R^{n_1}$ for $n_1>n_2$, and both parts are immediate. Let $r\in\{2,3\}$, and put $M_G:=|A|+2|B|$, so that $|v_n|\le M_GR^n$.

\emph{Growth.} Write $G(n)=2|B|\big(\operatorname{Re}(\eta\zeta^n)-t_n\big)$ with $\eta:=B/|B|$ and $t_n:=-A\sigma^n/(2|B|)$. Since $\sigma^n$ depends only on the parity of $n$, $t_n$ takes one value $t_+$ on even $n$ and one value $t_-$ on odd $n$; we treat the two parities as two one-angle problems. As $|B|^2\in K'$, the numbers $\eta$ and $t_\pm$ lie in $K'(|B|)$, of degree at most $D_{K'}$. Lemma~\ref{lem:oneangle}, applied for each parity, gives $|G(n)|\ge2|B|\,n^{-C'_G}$; enlarging the exponent to absorb the factor $2|B|$, we obtain
\begin{equation}\label{eq:classgrowth}
|v_n|\ge R^n\,n^{-C_G}\qquad(n\ge N_G),
\end{equation}
for explicit $C_G$ and $N_G$. With $|u_n-v_n|\le C_rR_1^n$ and $R_1<R$, this gives both inequalities of~\eqref{eq:growth} for all explicitly large $n$.

\emph{Separation.} Let $n_1>n_2\ge0$ and $d:=n_1-n_2$. Put $C_2:=(C_G+1)/\lambda_R$, with the explicit rational $\lambda_R\le\log R$ of Lemma~\ref{lem:logR}; then $C_2\log R\ge C_G+1$.
(a) If $d\ge C_2\log n_1$, then $|v_{n_2}|\le M_GR^{n_1-d}\le M_GR^{n_1}n_1^{-C_G-1}\le\frac12|v_{n_1}|$ for $n_1\ge\max(N_G,2M_G)$, by~\eqref{eq:classgrowth}; hence $|v_{n_1}-v_{n_2}|\ge\frac12R^{n_1}n_1^{-C_G}$.
(b) If $d<C_2\log n_1$, then $n_2>n_1-C_2\log n_1$ is large, and
\[
v_{n_1}-v_{n_2}=R^{n_2}\,G_d(n_2),\qquad G_d(n):=R^dG(n+d)-G(n)=A_d\sigma^n+2\operatorname{Re}(B_d\zeta^n),
\]
with $A_d:=A\big((\sigma R)^d-1\big)$ and $B_d:=B\big((R\zeta)^d-1\big)$. Here $B_d\ne0$ since $|R\zeta|=R>1$. As $R\zeta$ and $\sigma R$ are dominant roots, $h(B_d)\le h(B)+d\,h(\lambda_1)+\log2$ and $h(A_d)\le h(A)+d\,h(\sigma R)+\log2$; so $h(A_d),h(B_d)\le C_h(1+d)$ for an explicit $C_h$. Also $|B_d|\ge|B|(R^d-1)\ge|B|(R-1)$. Write $G_d(n)=2|B_d|(\operatorname{Re}(\eta_d\zeta^n)-t_{d,n})$ as before, again one problem per parity. Then $\eta_d=B_d/|B_d|$ and the values $t_{d,n}=-A_d\sigma^n/(2|B_d|)$ have heights at most $C'_h(1+d)$, using $h(|B_d|)\le h(B_d)$. They lie in $K'(|B_d|)$, of degree at most $D_{K'}$ for every $d$, since $|B_d|^2\in K'$. So Lemma~\ref{lem:oneangle} applies with constants $c_A,C_A$ that do not depend on $d$. Lemma~\ref{lem:oneangle} with $\mathcal{H}\le1+2C'_h(1+d)$ gives, for $n_2\ge c_A(1+2C'_h(1+d))$ (true for large $n_1$, as $d<C_2\log n_1$ and $n_2>n_1-C_2\log n_1$),
\[
|v_{n_1}-v_{n_2}|\ge R^{n_1-d}\cdot2|B|(R-1)\exp\big(-C_A(1+2C'_h(1+d))\log n_1\big)\ge R^{n_1}\exp\big(-C_3(\log n_1)^2\big),
\]
since $R^{-d}\ge n_1^{-C_2\log R}$ and $d<C_2\log n_1$. The exact zeros $\xi\zeta^{n_2}=1$ excluded in Lemma~\ref{lem:oneangle} would force $n_2=O(1+d)=O(\log n_1)$, which is false for large $n_1$.
In both cases $|v_{n_1}-v_{n_2}|\ge R^{n_1}\exp(-C_3(\log n_1)^2)\ge R^{(1-\varepsilon)n_1}$ for all explicitly large $n_1$, and the bound for $u$ follows from $|(u_{n_1}-u_{n_2})-(v_{n_1}-v_{n_2})|\le2C_rR_1^{n_1}$.
\end{proof}

\section{No zero-reaching component}\label{sec:neverzero}

In this section we prove parts~(1) and~(2) of Theorem~\ref{thm:main-cases}. The route is that of Nieuwveld and Ouaknine~\cite{NO25}: toric words (see~\cite{BKOVW25}), transducers and Sem\"enov's theorem. What allows it to run for every order $k$, every number $r$ of dominant roots and every torus dimension $D$ is the sign agreement of Corollary~\ref{cor:sign}, which rests on the effective growth and separation of Theorem~\ref{thm:growth}.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main-cases}(1)}]
Assume that $\Apos=\Azero=\emptyset$. By Lemma~\ref{lem:order}(2), $P_u\subseteq\{u_0,\dots,u_{N_1-1}\}$ is effectively finite, so its characteristic word ends in $0^\omega$, and $\MSO(\N;{<},P_u)$ is decidable by B\"uchi's theorem~\cite{Buchi62}.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main-cases}(2)}]
Assume that $\Apos\ne\emptyset$ and $\Azero=\emptyset$. By Lemma~\ref{lem:order}(2), $P_u$ is infinite, recursive and effectively sparse. By Proposition~\ref{prop:contraction}, decidability of $\MSO(\N;{<},P_u)$ reduces to deciding $\Acc_{\langle p_m\bmod M\rangle_{m=0}^\infty}$ for each fixed $M\ge2$.

Fix $M\ge2$, compute $P_M$ and $T_M$ for $\langle u_n\bmod M\rangle$ as in Lemma~\ref{lem:order}(3), set $T:=\lcm(T_M,q_0)$, and define the compact abelian Lie group
\[
G_{\gamma,M}:=\overline{\langle(\gamma,1\bmod T)\rangle}\subseteq\Ggam\times(\Z/T\Z).
\]
Since $q_0\mid T$ and $\Tzero$ is connected, $G_{\gamma,M}$ is the disjoint union of $T$ cosets of $\Tzero\cong\T^D$, and $\tilde\gamma:=(\gamma,1\bmod T)$ acts minimally on $G_{\gamma,M}$ by translation.

\smallskip\noindent\emph{Step 1 (A bounded sorting window).} Using Tarski--Seidenberg, compute $0<m_+\le M_+$ such that $m_+\le F_a(z)\le M_+$ for all $a\in\Apos$ and $z\in\T^D$. Compute $N_2\ge\max(N_1,N_{\mathrm{ord}},P_M)$ such that $C_rR_1^n<\frac12m_+R^n$ for all $n\ge N_2$. Then every $n\ge N_2$ with $n\bmod q_0\in\Aneg$ satisfies $u_n<0$ (Corollary~\ref{cor:sign}), while every $n\ge N_2$ with $n\bmod q_0\in\Apos$ satisfies $\frac12m_+R^n<u_n<2M_+R^n$. Set $W:=\lceil\log_R(4M_+/m_+)\rceil+1$. Whenever $n_1,n_2\ge N_2$ both lie in $\Apos\pmod{q_0}$ and $n_2\ge n_1+W$, we have
\[
u_{n_2}>\tfrac12m_+R^{n_1+W}>2M_+R^{n_1}>u_{n_1}.
\]

\smallskip\noindent\emph{Step 2 (A toric word that avoids the boundaries).} For $0\le j<j'\le W$, the shift-difference $w^{(j,j')}_n:=u_{n+j}-u_{n+j'}$ has the dominant part $v_{n+j}-v_{n+j'}=R^n\Delta_{j,j'}(\gamma^n)$, where
\[
\Delta_{j,j'}(z):=R^jF(\gamma^jz)-R^{j'}F(\gamma^{j'}z)\not\equiv0
\]
(as $R^j<R^{j'}$). By Corollary~\ref{cor:sign}(2), with $N_3:=\max(N_1,N_2)$,
\[
0<w^{(j,j')}_n\cdot\Delta_{j,j'}(\gamma^n)\qquad(\forall n\ge N_3,\ \forall\,0\le j<j'\le W).
\]
Thus, for every $n\ge N_3$, the point $\tilde\gamma^n$ avoids every boundary $\{\Delta_{j,j'}=0\}$ and lies in a unique open semialgebraic cell $U_\sigma\subset G_{\gamma,M}$, indexed by
\[
\sigma=\big(n\bmod T,\ (\sgn\Delta_{j,j'}(\gamma^n))_{0\le j<j'\le W}\big)\in\Sigma:=(\Z/T\Z)\times\{-,+\}^{\binom{W+1}2}.
\]
Let $\mathbf{w}_{\mathrm{tor}}\in\Sigma^\omega$ be the cell sequence of $(\tilde\gamma^{N_3+n})_{n\ge0}$. It is computable, since $\sgn\Delta_{j,j'}(\gamma^n)=\sgn w^{(j,j')}_n$ for $n\ge N_3$.

\smallskip\noindent\emph{Step 3 (A sliding-window transducer).} Call an index $i\ge N_3$ \emph{active} if $i\bmod q_0\in\Apos$. By Step~1, $u_m>u_n$ whenever $n,m$ are active and $m\ge n+W$. Read the letters of $\mathbf{w}_{\mathrm{tor}}$ at absolute times $n=N_3,N_3+1,\dots$; the letter at time $n$ is the cell $\sigma_n$ of $\tilde\gamma^n$. We construct a deterministic finite-state transducer $\mathcal{B}$ whose state is a sorted buffer of pending active indices, stored as offsets in $\{0,\dots,W\}$ relative to the current time $n$ (at most $W+1$ entries). $\mathcal{B}$ initializes its buffer with the active indices in $[N_3,N_3+W-1]$, sorted by their $u$-values (a finite computable datum). Upon reading $\sigma_n$, $\mathcal{B}$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item inserts $n+W$ if it is active, at the position given by the signs $\sgn(u_{n+j}-u_{n+W})=\sgn\Delta_{j,W}(\gamma^n)$ recorded in $\sigma_n$;
\item if $n$ is active, emits in increasing order the residues $u_i\bmod M$ of all buffered entries $i$ with $u_i\le u_n$ and removes them; if $n\bmod q_0\in\Aneg$, it emits nothing;
\item shifts the stored offsets by one.
\end{enumerate}
Each residue $u_i\bmod M$ is determined by $i\bmod T$ (as $i\ge N_3\ge P_M$ and $T_M\mid T$), which $\mathcal{B}$ reads from the first coordinate of $\sigma_n$. Every emitted value is emitted in its correct place: it lies below every value still buffered (by direct comparison) and below every $u_m$ with $m\ge n+W+1$ active (by Step~1), and every active $i$ is emitted no later than time $i$. Hence $\mathcal{B}(\mathbf{w}_{\mathrm{tor}})$ lists $u_i\bmod M$ over all active $i$ in increasing order of $u_i$. Since $\{u_i:\ i\text{ active}\}$ differs from $P_u$ only by the finitely many values $\{u_m:\ m<N_3\}\cap\N$, there are computable $K,K'\in\N$ with $\mathcal{B}(\mathbf{w}_{\mathrm{tor}})_{K'+j}=p_{K+j}\bmod M$ for all $j\ge0$.

\smallskip\noindent\emph{Step 4 (Effective almost periodicity of $\mathbf{w}_{\mathrm{tor}}$).} For a finite word $v=\sigma_0\cdots\sigma_{\ell-1}\in\Sigma^*$, define the open semialgebraic set $U_v:=\bigcap_{i=0}^{\ell-1}\tilde\gamma^{-i}U_{\sigma_i}\subseteq G_{\gamma,M}$, and test whether $U_v=\emptyset$ by Tarski--Seidenberg.
\begin{itemize}
\item If $U_v=\emptyset$, then $v$ never occurs in $\mathbf{w}_{\mathrm{tor}}$.
\item If $U_v\ne\emptyset$, minimality of $\tilde\gamma$ on the compact group $G_{\gamma,M}$ ensures that $\{\tilde\gamma^{-j}U_v:\ j\ge0\}$ covers $G_{\gamma,M}$, so $\bigcup_{j=0}^{K}\tilde\gamma^{-j}U_v=G_{\gamma,M}$ for some $K\in\N$. Testing this semialgebraic equality for $K=0,1,2,\dots$ by Tarski--Seidenberg terminates with a computable $K(v)$ such that $v$ occurs in every factor of $\mathbf{w}_{\mathrm{tor}}$ of length $K(v)+\ell$.
\end{itemize}
Thus $\mathbf{w}_{\mathrm{tor}}$ is effectively almost periodic, and $\Acc_{\mathbf{w}_{\mathrm{tor}}}$ is decidable by Theorem~\ref{thm:semenov}. Decidability of acceptance is preserved by deterministic finite-state transducers (Lemma~\ref{lem:transducer}) and by changing a finite prefix, so $\Acc_{\langle p_m\bmod M\rangle_{m=0}^\infty}$ is decidable for every $M\ge2$. Hence $\MSO(\N;{<},P_u)$ is decidable by Proposition~\ref{prop:contraction}.
\end{proof}

\section{Zero-reaching components}\label{sec:zero}

Throughout this section we assume that $\Apos=\emptyset$, $\Azero\ne\emptyset$, and that either $q_0=1$ or $u$ has no lower resonant partner in the sense of Definition~\ref{def:nolowerpartner} below; the second alternative enters the proof of Theorem~\ref{thm:pattern} at the three places listed in Section~\ref{sec:disconnected}. Note that $\Azero\ne\emptyset$ forces $D\ge1$, since $F_a$ is constant when $D=0$.

\subsection{The hypothesis for disconnected groups}\label{ss:hypothesis}

When $q_0\ge2$, the proof below needs the following hypothesis. It concerns the translates $V_0+h\thetat$ of a piece $V_0$ of the zero set of $F_a$ that lie in the zero set of $F_{(a+h)\bmod q_0}$; we call the corresponding functions $G_h$ resonant partners of $F_a$.

\begin{definition}[No lower resonant partner]\label{def:nolowerpartner}
Assume $q_0\ge2$, $\Apos=\emptyset$ and $\Azero\ne\emptyset$. We say that $u$ has \emph{no lower resonant partner} if the following two conditions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{(Uniform zero-locus dimension.)} There is $k_0\in\{0,\dots,D-1\}$ with $\dim_\R Z(F_a)=k_0$ for every $a\in\Azero$.
\item For every $a\in\Azero$ there exist:
\begin{itemize}
\item an irreducible $k_0$-dimensional real-algebraic component $V_0\subseteq Z(F_a)$;
\item a point $z_*\in V_0\cap\Reg_{k_0}(Z(F_a))\cap Z_+(F_a)$;
\item a local real-analytic chart $(\xi,\psi)\in U_*\times B_{D-k_0}(0,\rho_*)$ centred at $z_*$, with $V_0=\{\psi=0\}$ in the chart, where $U_*$ is a compact connected ball in $\R^{k_0}$ (a single point when $k_0=0$);
\item a nonempty open cone of normal directions $\Omega_*\subseteq S^{D-k_0-1}$ (a side $\Omega_*\subseteq\{+1,-1\}$ when $D-k_0=1$),
\end{itemize}
such that, writing $F_a(\xi,\tau\omega)=\sum_{m\ge m_0}P_m(\xi,\omega)\tau^m$ in polar coordinates $\psi=\tau\omega$, we have $P_{m_0}>0$ on $U_*\times\Omega_*$, and the following holds. For every $h\in\Z\setminus\{0\}$ with $V_0+h\thetat\subseteq Z(F_{(a+h)\bmod q_0})$ (where $(a+h)\bmod q_0$ may or may not equal $a$) whose function
\[
G_h(y):=R^hF_{(a+h)\bmod q_0}(y+h\thetat)
\]
has the same leading normal part as $F_a$, that is, $G_h(\xi,\tau\omega)=P_{m_0}(\xi,\omega)\tau^{m_0}+O(\tau^{m_0+1})$ on $U_*\times\Omega_*$, there is $\tau_*>0$ such that
\[
G_h(\xi,\tau\omega)>F_a(\xi,\tau\omega)\qquad\text{for all }(\xi,\omega)\in U_*\times\Omega_*\text{ and all }0<\tau<\tau_*.
\]
\end{enumerate}
\end{definition}

In words: a resonant partner that agrees with $F_a$ to leading normal order may not lie below it. In the proof of Theorem~\ref{thm:pattern}, a new value $R^{b}F_a(y)$, with $b$ large, is placed just above $F_{a_1}(x)$, at a point $y$ whose normal distance $\tau$ to $V_0$ tends to $0$ as $b$ grows. A partner with the same leading normal part and $G_h<F_a$ has $G_h/F_a\to1^-$. So for small $\tau$ the value $R^{b}G_h(y)$, which by~\eqref{eq:shift} is the value of $v$ at the index shifted by $h$, falls strictly between $F_{a_1}(x)$ and $R^{b}F_a(y)$, and breaks the required order of consecutive values. When $q_0=1$, this is avoided by starting from the lowest partner (Step~A of that proof). When $q_0\ge2$, the lowest partner may lie on another component. For $r\le3$ there is no lower resonant partner (Section~\ref{sec:r3}); we do not know an explicit example with $r\ge4$.

\begin{remark}\label{rem:uniformdim}
Condition~(i) holds automatically when $D=1$, since then each $Z(F_a)$ is finite. It also holds whenever $\min F_a<0<\max F_a$ for every $a\in\Azero$, in every dimension $D\ge1$: then $\dim_\R Z(F_a)=D-1$ for every $a\in\Azero$, by the first paragraph of the proof of Lemma~\ref{lem:stabilizer} below.
\end{remark}

\subsection{Reduction to a pattern statement}\label{ss:reduction}

By Lemma~\ref{lem:order}, $P_u$ is infinite, recursive and effectively sparse, and $(S_M,N_M)$ is computable for every $M\ge2$. So, by Proposition~\ref{prop:contraction}, decidability of $\MSO(\N;{<},P_u)$ follows once $\langle p_m\rangle$ is effectively prodisjunctive in the sense of~\cite[Definition~3]{NO25}: the suffix from $N_M$ of $\langle p_m\bmod M\rangle$ is then a recursive word in which every finite word over the computable alphabet $S_M$ occurs, so its acceptance problem is decidable by Theorem~\ref{thm:disjunctive}. This is the argument of~\cite[Lemma~15]{NO25}.

Effective prodisjunctivity, in turn, follows from the pattern statement (DPR) below, as in~\cite[Lemma~16]{NO25}. Indeed, fix $M\ge2$, $T:=2\lcm(T_M,q_0)\ge2$ and a word $s_1\cdots s_\ell\in S_M^\ell$. By the proof of Lemma~\ref{lem:order}(3), which works for any multiple of $\lcm(T_M,q_0)$ (here $\Apos=\emptyset$), there are $t_j\in\{0,\dots,T-1\}$ with $t_j\bmod q_0\in\Azero$ and $u_n\equiv s_j\pmod M$ for all $n\ge P_M$ with $n\equiv t_j\pmod T$. Let $N\ge\max(P_M,N_1,N_{\mathrm{ord}},N_{\mathrm{gr}}(1/3))$ satisfy $R^{\frac23N}>\max_{m<N_{\mathrm{ord}}}|u_m|$. Then the indices $n_1,\dots,n_\ell$ supplied by (DPR) satisfy:
\begin{itemize}
\item $0<u_{n_1}<\cdots<u_{n_\ell}$, by Lemma~\ref{lem:order}(1) and Corollary~\ref{cor:sign};
\item apart from $u_{n_2},\dots,u_{n_{\ell-1}}$, no $u_m$ with $m\ge N_{\mathrm{ord}}$ lies strictly between $u_{n_1}$ and $u_{n_\ell}$, by Lemma~\ref{lem:order}(1) and condition~(P4) of (DPR);
\item every $u_m$ with $m<N_{\mathrm{ord}}$ satisfies $u_m<R^{\frac23N}\le u_{n_1}$.
\end{itemize}
So $u_{n_1},\dots,u_{n_\ell}$ are consecutive elements of $P_u$, and $s_1\cdots s_\ell$ occurs in $\langle p_m\bmod M\rangle$ at a position that tends to infinity with $N$. Hence everything reduces to establishing the following statement.

Every finite word over $S_M$ is a factor of a longer one, so it suffices to treat words of length $\ell\ge2$.

\smallskip\noindent\emph{Target \textup{(DPR)}.} For every $\ell\ge2$, $N\ge1$, $T\ge2$ divisible by $q_0$, and $t_1,\dots,t_\ell\in\{0,\dots,T-1\}$ with $a_j:=t_j\bmod q_0\in\Azero$, there exist $n_1,\dots,n_\ell\in\N$ such that:
\begin{enumerate}[label=\textup{(P\arabic*)}]
\item $n_1,\dots,n_\ell\ge N$;
\item $n_j\equiv t_j\pmod T$ for $1\le j\le\ell$;
\item $0<v_{n_1}<v_{n_2}<\cdots<v_{n_\ell}$;
\item for all $m\in\N$, if $v_{n_1}<v_m<v_{n_\ell}$, then $m\in\{n_2,\dots,n_{\ell-1}\}$.
\end{enumerate}

\smallskip
Set $M_F:=\max_{a\in\Azero,\,z\in\T^D}|F_a(z)|>0$. For fixed $a_1\in\Azero$, $d\in\Z\setminus\{0\}$ and $0<\alpha<\beta<\sqrt R$, define the open semialgebraic \emph{slice set}
\[
\mathcal{J}_d(\alpha,\beta):=\Big\{x\in\T^D:\ F_{a_1}(x)>0\text{ and }\alpha F_{a_1}(x)<R^dF_{(a_1+d)\bmod q_0}(x+d\thetat)<\beta F_{a_1}(x)\Big\}.
\]
Note that $\mathcal{J}_d(\alpha,\beta)=\emptyset$ whenever $(a_1+d)\bmod q_0\in\Aneg$. By~\eqref{eq:shift}, for $n\equiv a_1\pmod{q_0}$ and $n+d\ge0$ we have $n\thetat\in\mathcal{J}_d(\alpha,\beta)$ if and only if $v_n>0$ and $\alpha v_n<v_{n+d}<\beta v_n$.

\subsection{From continuous patterns to discrete patterns}\label{ss:averaging}

The results of this subsection and the next two, namely Theorem~\ref{thm:averaging}, Lemmas~\ref{lem:kronecker} and~\ref{lem:grid}, and Theorem~\ref{thm:pattern}, generalize Lemmas~19--21 of Nieuwveld and Ouaknine~\cite{NO25}, which treat $D=1$ and two dominant roots, to every torus dimension $D$.

\begin{theorem}[Averaging principle]\label{thm:averaging}
Fix $\ell\ge2$, $T\ge2$ with $q_0\mid T$, and $t_1,\dots,t_\ell\in\{0,\dots,T-1\}$ with $a_j:=t_j\bmod q_0\in\Azero$. Suppose that there exist a nonempty open semialgebraic set $\mathcal{I}\subset\T^D$ with $c_{\min}:=\inf_{x\in\mathcal{I}}F_{a_1}(x)>0$, positive integers $b_2,\dots,b_\ell\ge1$, real numbers $1<\delta_2<\cdots<\delta_\ell<\sqrt R$, and an integer $D_0\ge1$ such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $b_j\equiv t_j-t_1\pmod T$ for $2\le j\le\ell$;
\item for all $x\in\mathcal{I}$:
\[
0<c_{\min}\le F_{a_1}(x)<R^{b_2}F_{a_2}(x+b_2\thetat)<\delta_2F_{a_1}(x)<\cdots<R^{b_\ell}F_{a_\ell}(x+b_\ell\thetat)<\delta_\ell F_{a_1}(x);
\]
\item for all integers $d<D_0$ with $d\notin\{0,b_2,\dots,b_\ell\}$, we have $\mathcal{I}\cap\mathcal{J}_d(1,\delta_\ell)=\emptyset$;
\item $\displaystyle\sum_{d=D_0,\ d\notin\{b_2,\dots,b_\ell\}}^\infty\mu(\mathcal{J}_d(1,\delta_\ell))<\frac1{10}\mu(\mathcal{I})$.
\end{enumerate}
Then for all sufficiently large $N$, at least $\frac45\frac{\mu(\mathcal{I})}TN$ integers $n\in[N,2N]$ with $n\equiv t_1\pmod T$ satisfy \textup{(DPR)} with $n_1:=n$ and $n_j:=n+b_j$ \textup{(}$2\le j\le\ell$\textup{)}. In particular \textup{(DPR)} holds for every $N\ge1$.
\end{theorem}

\begin{proof}
Set $K_{\mathcal{I}}:=\lceil\log_R(\delta_\ell M_F/c_{\min})\rceil+2$, and for $D_\star\ge D_0$ define the closed semialgebraic set
\[
E_{D_\star}:=\bigcup_{a\in\Azero}\big\{y\in\T^D:\ 0\le F_a(y)\le\delta_\ell M_FR^{-D_\star}\big\}.
\]
Since each $F_a\not\equiv0$ is real-analytic on the connected torus $\T^D$, we have $\mu(Z(F_a))=0$, and hence $\mu(E_{D_\star})\to0$ as $D_\star\to\infty$. Fix a constant $D_\star\ge D_0$, independent of $N$, such that $4K_{\mathcal{I}}\,\mu(E_{D_\star})<\frac{\mu(\mathcal{I})}{10T}$.

Let $N_0:=\max(N_{\mathrm{ord}},N_{\mathrm{gr}}(1/3))$ and take $N\ge N_0+2\log_R(\delta_\ell M_F)+2$ large enough that
\[
c_{\min}R^N>\max_{0\le m<N_0}\max(|u_m|,|v_m|)+C_rR_1^N.
\]
This guarantees simultaneously that (i) $|v_m|\ge R^{\frac23m}$ for all $m\ge N$, and (ii) any $m\in\N$ with $v_m>v_n\ge c_{\min}R^N$ (or with $u_m>u_n$) satisfies $m\ge N_0\ge N_{\mathrm{ord}}$, so that Lemma~\ref{lem:order}(1) transfers all strict inequalities between $v$ and $u$. Define
\begin{align*}
G(N)&:=\{n\in[N,2N]:\ n\equiv t_1\pmod T,\ n\thetat\in\mathcal{I}\},\\
B_1(N)&:=\{n\in G(N):\ \exists\,d\in[D_0,D_\star)\setminus\{b_2,\dots,b_\ell\},\ n\thetat\in\mathcal{J}_d(1,\delta_\ell)\},\\
B_2(N)&:=\{n\in G(N):\ \exists\,d\ge D_\star,\ n\thetat\in\mathcal{J}_d(1,\delta_\ell)\}.
\end{align*}
By~\eqref{eq:shift} and~(a), (b), every $n\in G(N)$ satisfies conditions~(P1)--(P3) of (DPR). Any failure of condition~(P4) at $m=n+d$, with $d\notin\{0,b_2,\dots,b_\ell\}$, yields $n\thetat\in\mathcal{I}\cap\mathcal{J}_d(1,\delta_\ell)$, hence $d\ge D_0$ by~(c), so $n\in B_1(N)\cup B_2(N)$. We now bound the three sets as $N\to\infty$.

\smallskip\noindent\emph{Step 1 (The set $G(N)$).} Since $q_0\mid T$ and $\overline{\langle q_0\thetat\rangle}=\T^D$ is connected, the sequence $\{(kT+t_1)\thetat:\ k\ge0\}$ is equidistributed in $\T^D$. Since $\mathcal{I}$ is open semialgebraic, $\mu(\partial\mathcal{I})=0$, and Weyl's criterion~\cite{KN74} gives $|G(N)|/N\to\mu(\mathcal{I})/T$.

\smallskip\noindent\emph{Step 2 (The set $B_1(N)$).} For each $d\in[D_0,D_\star)$, the boundary $\partial\mathcal{J}_d(1,\delta_\ell)$ lies in the zero sets of $F_{a_1}$ and of $R^dF_{(a_1+d)\bmod q_0}(\cdot+d\thetat)-c\,F_{a_1}$ for $c\in\{1,\delta_\ell\}$, none of which vanishes identically. Indeed, $F_{a_1}\not\equiv0$. If $R^dF_{(a_1+d)\bmod q_0}(\cdot+d\thetat)\equiv cF_{a_1}$, then evaluating at $x=n\thetat$ with $n\equiv a_1\pmod{q_0}$ gives $v_{n+d}=cv_n$ for all such $n$, by~\eqref{eq:shift}. The numbers $\lambda_j^{q_0}$ ($j\le r$) are distinct by non-degeneracy, so this forces $\alpha_j\lambda_j^{a_1}(\lambda_j^d-c)=0$, that is, $\lambda_j^d=c$, for every dominant $j$. This is impossible, since $|\lambda_j^d|=R^d>\sqrt R>c$. Thus each $\mathcal{J}_d(1,\delta_\ell)$ is Jordan measurable, and Weyl equidistribution on the fixed finite range $[D_0,D_\star)$ gives
\[
\limsup_{N\to\infty}\frac{|B_1(N)|}N\le\frac1T\sum_{\substack{d=D_0\\d\notin\{b_2,\dots,b_\ell\}}}^{D_\star-1}\mu(\mathcal{J}_d(1,\delta_\ell))<\frac{\mu(\mathcal{I})}{10T}.
\]

\smallskip\noindent\emph{Step 3 (The set $B_2(N)$).} Suppose that $n\in B_2(N)$ is witnessed by $d\ge D_\star$, and set $m:=n+d>N$. By Theorem~\ref{thm:growth}(1),
\[
R^{\frac23m}\le|v_m|<\delta_\ell M_FR^n\ \Longrightarrow\ m<\tfrac32n+\tfrac32\log_R(\delta_\ell M_F)\le3N+\tfrac32\log_R(\delta_\ell M_F)<4N,
\]
since $n\le2N$ and, by the choice of $N$, $N>2\log_R(\delta_\ell M_F)$. So $m\in[N,4N]$. Moreover $0<F_{m\bmod q_0}(m\thetat)<\delta_\ell M_FR^{-D_\star}$, so $m\thetat\in E_{D_\star}$. If the same $m$ witnesses both $n,n'\in G(N)$, then $c_{\min}R^n\le v_n<v_m<\delta_\ell v_{n'}\le\delta_\ell M_FR^{n'}$, and symmetrically $c_{\min}R^{n'}<\delta_\ell M_FR^n$, forcing $|n-n'|<\log_R(\delta_\ell M_F/c_{\min})<K_{\mathcal{I}}$. Thus each $m\in[N,4N]$ with $m\thetat\in E_{D_\star}$ witnesses at most $K_{\mathcal{I}}$ indices $n\in B_2(N)$. Since $\partial E_{D_\star}$ is contained in a finite union of analytic level hypersurfaces, of measure $0$, Weyl equidistribution on $m\in[N,4N]$ (split modulo $q_0$) gives $\#\{m\in[N,4N]:\ m\thetat\in E_{D_\star}\}=(3\mu(E_{D_\star})+o(1))N$, whence
\[
\limsup_{N\to\infty}\frac{|B_2(N)|}N\le3K_{\mathcal{I}}\,\mu(E_{D_\star})\le4K_{\mathcal{I}}\,\mu(E_{D_\star})<\frac{\mu(\mathcal{I})}{10T}.
\]

Since both $\limsup$ bounds are strict,
\[
\liminf_{N\to\infty}\frac{|G(N)\setminus(B_1(N)\cup B_2(N))|}N>\frac{\mu(\mathcal{I})}T-\frac{2\mu(\mathcal{I})}{10T}=\frac45\frac{\mu(\mathcal{I})}T>0,
\]
which gives the count for all sufficiently large $N$.
\end{proof}

\subsection{Four analytic and Diophantine lemmas}\label{ss:lemmas}

We state four lemmas on $\T^D$; they are proved in Appendix~\ref{app:lemmas}.

\begin{lemma}[Sublevel sets]\label{lem:sublevel}
Let $U_0\subset\R^{k_0}$ \textup{(}$k_0\ge1$\textup{)} be a compact connected analytic ball, and let $\mathcal{V}\subset C^\omega(U_0,\R)$ be a finite-dimensional real vector space of functions that are real-analytic on a neighbourhood of $U_0$. Then there exist constants $C_{\mathrm{sub}}>0$ and $\beta=1/M$ \textup{(}$M\in\N$, $M\ge1$\textup{)} such that for every nonzero $g\in\mathcal{V}$ and every $\zeta>0$,
\[
\operatorname{vol}_{k_0}\big(\{\xi\in U_0:\ |g(\xi)|\le\zeta\}\big)\le C_{\mathrm{sub}}\cdot\Big(\frac{\zeta}{\|g\|_{L^\infty(U_0)}}\Big)^\beta.
\]
\end{lemma}

\begin{corollary}[Exponential decay of $\mu(\mathcal{J}_d)$]\label{cor:decay}
There are constants $C_L>0$ and $\alpha>0$ such that $\mu(\{y\in\T^D:\ |F_a(y)|\le\zeta\})\le C_L\zeta^\alpha$ for all $a\in\Azero$ and $\zeta>0$. Hence, for every choice of $a_1\in\Azero$, all $d\ge1$ and all $1<\bar\delta<\sqrt R$,
\[
\mu(\mathcal{J}_d(1,\bar\delta))\le C_L(\bar\delta M_F)^\alpha R^{-\alpha d}.
\]
\end{corollary}

\begin{lemma}[Effective Kronecker equidistribution]\label{lem:kronecker}
Let $T\ge2$ satisfy $q_0\mid T$. There exists $C_9>0$, depending only on $\thetat$, $D$ and $T$, such that for every $z_0\in\T^D$, every $t\in\{0,\dots,T-1\}$, and every sufficiently small open cube $Q\subset\T^D$ of side $\varepsilon>0$, there exists $b\equiv t\pmod T$ with $\varepsilon^{-C_9}\le b\le2\varepsilon^{-C_9}$ and $z_0-b\thetat\in\frac12Q$. Here $\frac12Q$ denotes the open cube with the same centre as $Q$ and side $\varepsilon/2$.
\end{lemma}

\begin{lemma}[Clean sub-cubes]\label{lem:grid}
Let $a_1\in\Azero$, let $\mathcal{I}\subset\T^D$ be a nonempty open semialgebraic set, $D_0\ge1$, $1<\bar\delta<\sqrt R$, and let $\mathcal{B}\subset\N$ be finite, such that $\sum_{d\ge D_0,\,d\notin\mathcal{B}}\mu(\mathcal{J}_d(1,\bar\delta))<\frac1{10}\mu(\mathcal{I})$ and $\mathcal{I}\cap\mathcal{J}_d(1,\bar\delta)=\emptyset$ for all $d<D_0$ with $d\notin\{0\}\cup\mathcal{B}$. Then there exist $c_2>0$, $\varepsilon_1>0$ and $N_0\in\N$ such that for every $\varepsilon=\varepsilon_1/N$ with an integer $N\ge N_0$ there is an open cube $Q_\varepsilon\subset\mathcal{I}$ of side $\varepsilon$ satisfying $Q_\varepsilon\cap\mathcal{J}_d(1,\bar\delta)=\emptyset$ for all $d<c_2\varepsilon^{-1}$ with $d\notin\{0\}\cup\mathcal{B}$.
\end{lemma}

For the last lemma we write translates as $V+t:=\{z+t:\ z\in V\}$ for $V\subseteq\T^D$ and $t\in\T^D$.

\begin{lemma}[Stabilizer subtorus and separation]\label{lem:stabilizer}
For every $b\in\Azero$, $\dim_\R Z(F_b)=\dim_\R Z_+(F_b)$. Assume either $q_0=1$, or condition~(i) of Definition~\ref{def:nolowerpartner}; in both cases $k_0:=\dim_\R Z(F_b)\in\{0,\dots,D-1\}$ is the same for all $b\in\Azero$. Fix $a\in\Azero$, and let $V_0$ be an irreducible $k_0$-dimensional real-algebraic component of $Z(F_a)\subset(S^1)^D$ meeting $\Reg_{k_0}(Z(F_a))\cap Z_+(F_a)$. Define
\[
T_{\mathrm{bad}}(V_0,b):=\big\{t\in\T^D:\ V_0+t\subseteq Z(F_b)\big\}\quad(b\in\Azero),\qquad T_{\mathrm{bad}}(V_0):=\bigcup_{b\in\Azero}T_{\mathrm{bad}}(V_0,b).
\]
Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $T_{\mathrm{bad}}(V_0)$ is a finite union of cosets $\bigcup_{j=1}^s(t_j+H_0)$ of the proper closed stabilizer subgroup $H_0:=\{t\in\T^D:\ V_0+t=V_0\}\subsetneq\T^D$, with algebraic coset representatives $t_j\in\T^D(\Qbar)$, that is, with $e^{it_{j,1}},\dots,e^{it_{j,D}}$ algebraic.
\item The set $H_{\mathrm{bad}}(V_0):=\{h\in\Z:\ h\thetat\in T_{\mathrm{bad}}(V_0)\}$ is finite, of cardinality at most $sq_0$.
\item There exist constants $c_4>0$ and $C_{\mathrm{Mat}}>0$ such that for every $h\in\Z\setminus H_{\mathrm{bad}}(V_0)$,
\[
\operatorname{dist}_{\T^D}\big(h\thetat,\ T_{\mathrm{bad}}(V_0)\big)\ge c_4\cdot(|h|+1)^{-C_{\mathrm{Mat}}}.
\]
\end{enumerate}
\end{lemma}

\subsection{The continuous pattern lemma}\label{ss:pattern}

\begin{theorem}[Continuous pattern lemma]\label{thm:pattern}
Under the standing assumptions of this section, for every $\ell\ge2$, $T\ge2$ with $q_0\mid T$, and $t_1,\dots,t_\ell\in\{0,\dots,T-1\}$ with $a_j:=t_j\bmod q_0\in\Azero$, there exist a nonempty open semialgebraic set $\mathcal{I}\subset\T^D$, integers $b_2,\dots,b_\ell\ge1$, real numbers $1<\delta_2<\cdots<\delta_\ell<\sqrt R$, and an integer $D_0\ge1$ satisfying conditions~\textup{(a)--(d)} of Theorem~\textup{\ref{thm:averaging}}.
\end{theorem}

\begin{proof}
\emph{Plan of the proof.} By~\eqref{eq:shift}, conditions (a)--(d) of Theorem~\ref{thm:averaging} ask for an open set $\mathcal{I}$ of points $x=n\thetat$ at which $v_{n+b_2},\dots,v_{n+b_\ell}$ lie in prescribed increasing windows just above $v_n$, while the other shifts $n+d$ put a value of $v$ into the window $(v_n,\delta_\ell v_n)$ only for $x$ in a set of small measure. We build $\mathcal{I}$ by adding one value at a time, by induction on $k$. Since $b_k$ is large, $R^{b_k}F_{a_k}(y)$ has the size of $F_{a_1}(x)$ only when $F_{a_k}(y)\approx R^{-b_k}$, that is, when $y=x+b_k\thetat$ is very close to the zero set of $F_{a_k}$. So we fix a point $z_{\mathrm{bot}}$ of this zero set (Step~A), and choose $b_k$ such that $z_{\mathrm{bot}}-b_k\thetat$ lies in a small cube of $\mathcal{I}_{k-1}$ (Step~B, by Lemmas~\ref{lem:grid} and~\ref{lem:kronecker}). Near $z_{\mathrm{bot}}$, $F_{a_k}$ vanishes to some order $m_0$ in the normal direction. On a polar cone of normal directions where its leading term $P_{m_0}$ is positive, $F_{a_k}\approx P_{m_0}\tau^{m_0}$, so the window fixes the normal distance $\tau\asymp R^{-b_k/m_0}$ and yields a set $W_k$ of explicitly bounded measure. Step~C excludes the other shifts $d$ in four regimes. The dangerous shifts are the resonant partners $d=b_k+h$, for which $h\thetat$ carries the piece of zero set through $z_{\mathrm{bot}}$ into a zero set again: their values $R^{b_k}G_h(y)$ have the same size as $R^{b_k}F_{a_k}(y)$. When $q_0=1$, we take for $z_{\mathrm{bot}}$ a point of the lowest partner, the bottom partner $V_{\mathrm{bot}}$. Every other resonant partner then lies above $R^{b_k}F_{a_k}(y)$ by a factor at least $1+c_{\mathrm{gap}}\tau^\kappa$, and the ceiling $\bar\delta_k$ is chosen below that factor. When $q_0\ge2$, the lowest partner may lie on another component, and Definition~\ref{def:nolowerpartner} is used instead (Section~\ref{sec:disconnected}). Step~D extracts from $W_k$ an open semialgebraic set $\mathcal{I}_k$ with (I1)--(I3).

Let $k_0$ be the common dimension $\dim_\R Z(F_a)$, $a\in\Azero$ (when $q_0=1$ there is only the component $a=0$). We first attach to every $a\in\Azero$ local data near a piece of its zero set (Step~A). The base case of the induction uses these data for every $a\in\Azero$ at once, so we fix them for all $a\in\Azero$ before the induction starts. We then prove by induction on $k=1,\dots,\ell$ that there exist $b_2,\dots,b_k\ge1$ with $b_j\equiv t_j-t_1\pmod T$, real numbers
\[
1=\delta'_1<\underline{\delta}_2<\delta'_2<\cdots<\underline{\delta}_k<\delta'_k<\bar\delta_k<\sqrt R,
\]
a nonempty open semialgebraic set $\mathcal{I}_k\subset\T^D$ (a finite union of open coordinate boxes) with $c_{\min}:=\inf_{\mathcal{I}_k}F_{a_1}>0$, and $D_k\ge1$ satisfying:
\begin{itemize}
\item[(I1)] for all $x\in\mathcal{I}_k$ and $2\le j\le k$: $\underline{\delta}_jF_{a_1}(x)<R^{b_j}F_{a_j}(x+b_j\thetat)<\delta'_jF_{a_1}(x)$;
\item[(I2)] for all $d<D_k$ with $d\notin\{0,b_2,\dots,b_k\}$: $\mathcal{I}_k\cap\mathcal{J}_d(1,\bar\delta_k)=\emptyset$;
\item[(I3)] $\sum_{d=D_k,\,d\notin\{b_2,\dots,b_k\}}^\infty\mu(\mathcal{J}_d(1,\bar\delta_k))<\frac1{10}\mu(\mathcal{I}_k)$.
\end{itemize}
The inductive step consists of Steps~B--D. In Steps~A--D, $(\xi,\psi)$ denote local chart coordinates on $\T^D$ and $\tau>0$ a radial variable.

\smallskip\noindent\emph{Step A (Local structure in a polar cone, and ordering of resonant partners).} Fix $a\in\Azero$. Fix an irreducible $k_0$-dimensional real-algebraic component $V_0\subseteq Z(F_a)$ meeting $\Reg_{k_0}(Z(F_a))\cap Z_+(F_a)$; when $q_0\ge2$, we take the $V_0$, $z_*$, chart and cone $\Omega_*$ supplied by Definition~\ref{def:nolowerpartner}. By Lemma~\ref{lem:stabilizer}(2), the set $H_{\mathrm{bad}}(V_0)=\{h_1,\dots,h_q\}$ is finite; it contains $0$. The functions
\[
G_j(y):=R^{h_j}F_{(a+h_j)\bmod q_0}(y+h_j\thetat)\qquad(1\le j\le q)
\]
are pairwise distinct, since the moduli of their Fourier coefficients differ by the factors $R^{h_j-h_{j'}}\ne1$.

\emph{Case $k_0\ge1$.} Pick a smooth point $z_*\in V_0\cap\Reg_{k_0}(Z(F_a))\cap Z_+(F_a)$ and local real-analytic coordinates $(\xi,\psi)\in U_0\times B_{D-k_0}(0,\rho_0)$ centred at $z_*$, where $U_0\subset\R^{k_0}$ is a compact connected analytic ball with $U_0\times\{0\}\subset Z_+(F_a)$ (when $q_0\ge2$, $z_*$ and the chart are those of Definition~\ref{def:nolowerpartner}, and $U_0\subseteq U_*$), such that $V_0\cap(U_0\times B(0,\rho_0))=U_0\times\{0\}$. In polar coordinates $\psi=\tau\omega$, with $\tau>0$ and $\omega\in S^{D-k_0-1}$ (for $k_0=D-1$, $S^0=\{+1,-1\}$), expand
\[
F_a(\xi,\tau\omega)=\sum_{m\ge m_0}P_m(\xi,\omega)\,\tau^m\quad(P_{m_0}\not\equiv0),\qquad G_j(\xi,\tau\omega)=\sum_{m\ge m_j}P_m^{(j)}(\xi,\omega)\,\tau^m.
\]
\emph{Positivity of $P_{m_0}$.} By the dichotomy in the first paragraph of the proof of Lemma~\ref{lem:stabilizer}, either (i) $\min F_a<0$, which forces $k_0=D-1$ and $S^0=\{+1,-1\}$, so that $F_a(\xi,\pm \tau)=P_{m_0}(\xi,\pm1)\tau^{m_0}+O(\tau^{m_0+1})$ must satisfy $P_{m_0}(\xi,+1)>0$ or $P_{m_0}(\xi,-1)>0$ on a nonempty open subset of $U_0$ (as $U_0\times\{0\}\subset Z_+(F_a)=\overline{\{F_a>0\}}\cap Z(F_a)$); or (ii) $\min F_a=0$, so $F_a\ge0$ everywhere on $\T^D$, forcing $P_{m_0}(\xi,\omega)\ge0$ everywhere on $U_0\times S^{D-k_0-1}$, and hence $P_{m_0}(\xi,\omega)>0$ on a nonempty open subset (since $P_{m_0}\not\equiv0$).

Shrinking $U_0$ and selecting a small open cone $\Omega_{\mathrm{cone}}\subset S^{D-k_0-1}$ (with compact closure inside $\Omega_*$ when $q_0\ge2$) that avoids the proper real-analytic zero loci of $P_{m_0}$, of all $P_{m_j}^{(j)}$, and of the leading $\tau$-coefficients of all pairwise differences $G_j-G_{j'}$ ($j\ne j'$; $G_j-G_{j'}\not\equiv0$ as their Fourier moduli differ), we obtain:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $0<a_{\min}\le P_{m_0}(\xi,\omega)\le a_{\max}$ on $U_0\times\Omega_{\mathrm{cone}}$;
\item every $G_j$ with $m_j\ne m_0$ or $P_{m_0}^{(j)}<0$ satisfies $G_j/F_a\notin[R^{-1/2},R^{1/2}]$ for all small $\tau>0$;
\item on the resonant subset $\mathcal{R}:=\{j:\ m_j=m_0,\ P_{m_0}^{(j)}>0\text{ on }U_0\times\Omega_{\mathrm{cone}}\}$, the functions $G_j$ are strictly ordered, uniformly on $U_0\times(0,\tau_0)\times\Omega_{\mathrm{cone}}$, with separation $\min_{j\ne j'\in\mathcal{R}}|G_j-G_{j'}|/G_j\ge c_{\mathrm{gap}}\tau^\kappa$ for some $c_{\mathrm{gap}}>0$ and $\kappa\in\N$.
\end{enumerate}
The range in item~(2) is the one that matters: in Step~C, a partner can enter the window $(F_{a_1}(x),\bar\delta_kF_{a_1}(x))$ while $R^{b_k}F_{a_k}\in(\underline{\delta}_k,\delta'_k)F_{a_1}(x)$ only if $G_j/F_a\in(1/\delta'_k,\bar\delta_k/\underline{\delta}_k)\subset(R^{-1/2},R^{1/2})$.
\begin{itemize}
\item \emph{If $q_0=1$} (Theorem~\ref{thm:main-cases}(3)(a)). Beforehand, shrink $U_0$ so that $U_0\times\{0\}$ avoids $\mathrm{Sing}_{k_0}(Z(F))-h_j\thetat$ for every $j$; this is possible because each $(V_0+h_j\thetat)\cap\mathrm{Sing}_{k_0}(Z(F))$ has dimension $<k_0$ inside the $k_0$-dimensional component $V_0+h_j\thetat$ of $Z(F)$. Then every translate of the patch consists of regular points. Let $j_{\min}\in\mathcal{R}$ minimize $G_j$ on $U_0\times(0,\tau_0)\times\Omega_{\mathrm{cone}}$, and shift $V_0\mapsto V_{\mathrm{bot}}:=V_0+h_{j_{\min}}\thetat$ and $z_*\mapsto z_{\mathrm{bot}}:=z_*+h_{j_{\min}}\thetat$, keeping the translated chart and the same cone $\Omega_{\mathrm{cone}}$, on which $F$ is positive near $z_{\mathrm{bot}}$ because $P_{m_0}^{(j_{\min})}>0$ there. We stay on the unique component $a=0$, and $H_{\mathrm{bad}}(V_{\mathrm{bot}})=H_{\mathrm{bad}}(V_0)-h_{j_{\min}}$. Every partner $h\in H_{\mathrm{bad}}(V_{\mathrm{bot}})\setminus\{0\}$ in $\mathcal{R}$ then lies strictly above: $R^hF(y+h\thetat)>(1+c_{\mathrm{gap}}\tau^\kappa)F(y)$. After the shift every datum is replaced by its translate. With $y':=y+h_{j_{\min}}\thetat$, the chart is $y'=(\xi,\tau\omega)+h_{j_{\min}}\thetat$, with the same $U_0$, $\Omega_{\mathrm{cone}}$ and Lipschitz constant; $H_{\mathrm{bad}}(V_{\mathrm{bot}})=H_{\mathrm{bad}}(V_0)-h_{j_{\min}}$; the partners of $V_{\mathrm{bot}}$ are the $h'=h_j-h_{j_{\min}}$ with $j\in\mathcal{R}$, and $R^{h'}F(y'+h'\thetat)=R^{-h_{j_{\min}}}G_j(y)$, so their ratios to the new base function $F(y')=R^{-h_{j_{\min}}}G_{j_{\min}}(y)$ are the ratios $G_j/G_{j_{\min}}$. Hence $m_0$, $\kappa$ and $c_{\mathrm{gap}}$ are unchanged, $P_{m_0}$ becomes $R^{-h_{j_{\min}}}P^{(j_{\min})}_{m_0}$ (which rescales $a_{\min}$ and $a_{\max}$), and $\tau_0$ is shrunk if necessary so that item~(2) holds for the ratios $G_j/G_{j_{\min}}$.
\item \emph{If $q_0\ge2$} (Theorem~\ref{thm:main-cases}(3)(b)). Set $V_{\mathrm{bot}}:=V_0$ and $z_{\mathrm{bot}}:=z_*$. By Definition~\ref{def:nolowerpartner}, a partner whose leading normal part equals $P_{m_0}$ lies above $F_a$ on $U_*\times\Omega_*$. For every other $j\in\mathcal{R}$, the analytic ratio $P_{m_0}^{(j)}/P_{m_0}$ is not identically $1$, and we shrink $U_0$ and $\Omega_{\mathrm{cone}}$, the latter with its closure inside the open dense set where none of these finitely many ratios equals $1$, so that each ratio is either $>1$ or $<1$ throughout. Hence, by compactness of $U_0\times\overline{\Omega_{\mathrm{cone}}}$, every lower partner $j\in\mathcal{R}$, that is, one with $G_j<G_0$, satisfies $P_{m_0}^{(j)}/P_{m_0}\le c_{\mathrm{lo}}(a)<1$ on $U_0\times\Omega_{\mathrm{cone}}$; and every upper partner $j\in\mathcal{R}$, one with $G_j>G_0$, satisfies $G_j>(1+c_{\mathrm{gap}}\tau^\kappa)F_a$. In Regime~2 below, the bound $c_{\mathrm{lo}}(a)<1$ and the choice $\bar\delta_1<c_{\mathrm{lo}}(a)^{-1}$ of the base case force $R^{b_k+h_j}F_{(a_k+h_j)\bmod q_0}(y+h_j\thetat)<F_{a_1}(x)$, strictly below.
\end{itemize}

\emph{Case $k_0=0$.} Then $V_0=\{z_0\}$ is an isolated algebraic point in $\T^D(\Qbar)$, and $F_a(z_0+\tau\omega)=P_{m_0}(\omega)\tau^{m_0}+O(\tau^{m_0+1})$ with $P_{m_0}\not\equiv0$ on $S^{D-1}$. There are two cases.
\begin{itemize}
\item[(i)] $D\ge2$. Then $\dim Z(F_a)=0<D-1$, so by the dichotomy in the proof of Lemma~\ref{lem:stabilizer}, $\min F_a=0$, $F_a\ge0$ everywhere, $P_{m_0}\ge0$, and $P_{m_0}>0$ on a nonempty open cone.
\item[(ii)] $D=1$. An isolated zero may then change sign (for example $u_n=(3+4i)^n+(3-4i)^n$ gives $F(x)=2\cos x$ and $\min F=-2$), so we do not assume $\min F_a=0$. Here $S^0=\{+1,-1\}$ and $P_{m_0}(\omega)=c_{m_0}\omega^{m_0}$, where $c_{m_0}=F_a^{(m_0)}(z_0)/m_0!\ne0$ is the first nonzero Taylor coefficient. As $z_0\in Z_+(F_a)$, the set of sides $\{\omega\in\{\pm1\}:\ c_{m_0}\omega^{m_0}>0\}$ is nonempty (both sides if $m_0$ is even, the side $\omega=\sgn(c_{m_0})$ if $m_0$ is odd), and we fix one such side as $\Omega_{\mathrm{cone}}$ (for $q_0\ge2$, a side in $\Omega_*$).
\end{itemize}
In both cases we perform the same polar-cone expansion $y=z_0+\tau\omega$, $\omega\in\Omega_{\mathrm{cone}}$ (where $P_{m_0}(\omega)>0$), with the partner ordering, the exclusion range $[R^{-1/2},R^{1/2}]$ of item~(2) and the gap estimate of item~(3) all taken on that side only. We set $V_{\mathrm{bot}}:=\{z_{\mathrm{bot}}\}$ by the same shift when $q_0=1$, carrying the same side $\Omega_{\mathrm{cone}}$ to $z_{\mathrm{bot}}$ (translation preserves orientation, and the bottom partner is positive on that side), and $z_{\mathrm{bot}}:=z_0$ when $q_0\ge2$. At a zero where $F_a\ge0$ on both sides, the cone argument above applies unchanged.

\emph{Data fixed before the induction.} We fix, for every $a\in\Azero$, the data of Step~A: $V_0$, $z_*$, the chart, $U_0$, $\Omega_{\mathrm{cone}}$, $H_{\mathrm{bad}}(V_0)$, the functions $G_j$, the set $\mathcal{R}$, $V_{\mathrm{bot}}$, $z_{\mathrm{bot}}$, the constants $m_0$, $a_{\min}$, $a_{\max}$, $c_{\mathrm{gap}}$, $\kappa$, $\tau_0$, and, when $q_0\ge2$, $c_{\mathrm{lo}}(a)$ (if $a$ has no lower partner, no bound $c_{\mathrm{lo}}(a)$ is used). These data depend only on $u$ and $a$; they do not depend on $\ell$, $T$, the $t_j$, or the step $k$ of the induction.

\smallskip\noindent\emph{Base case ($k=1$).} Set $c_\star:=\frac12\max F_{a_1}>0$ and $d_{\mathrm{neg}}:=\lceil\log_R(M_F/c_\star)\rceil+1$; then $\mathcal{J}_d(1,\sqrt R)\cap\{F_{a_1}\ge c_\star\}=\emptyset$ for all $d\le-d_{\mathrm{neg}}$. For each of the finitely many $d$ with $-d_{\mathrm{neg}}<d\le-1$, the function $R^dF_{(a_1+d)\bmod q_0}(x+d\thetat)-F_{a_1}(x)$ is not identically zero (the Fourier moduli differ by the factor $R^d<1$). Pick $x^*\in\T^D$ with $F_{a_1}(x^*)>c_\star$ avoiding those finitely many hypersurfaces, and choose a small open coordinate box $\mathcal{I}_1$ around $x^*$ on which $F_{a_1}>c_\star$, and $\bar\delta_1\in(1,\sqrt R)$ sufficiently close to $1$ such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathcal{I}_1\cap\mathcal{J}_d(1,\bar\delta_1)=\emptyset$ for all $d\le-1$;
\item when $q_0\ge2$, $\bar\delta_1$ is strictly smaller than every lower-partner threshold ratio $c_{\mathrm{lo}}(a)^{-1}>1$ of Step~A, over the finite set $a\in\Azero$ (for these partners $G_j/F_a$ tends to $P^{(j)}_{m_0}/P_{m_0}\le c_{\mathrm{lo}}(a)<1$, so the gap does not shrink as $\tau\to0$);
\item $\sum_{d=1}^\infty\mu(\mathcal{J}_d(1,\bar\delta_1))<\frac1{10}\mu(\mathcal{I}_1)$. This is possible by dominated convergence: $\mu(\mathcal{J}_d(1,\bar\delta))\to0$ as $\bar\delta\to1^+$ for each $d$, and $\mu(\mathcal{J}_d(1,\bar\delta))\le C_L(\sqrt RM_F)^\alpha R^{-\alpha d}$ by Corollary~\ref{cor:decay}.
\end{enumerate}
This establishes (I1)--(I3) for $k=1$ with $D_1=1$.

\smallskip\noindent\emph{Inductive step ($k-1\to k$, $2\le k\le\ell$).} Set $\underline{\delta}_k:=\frac12(\delta'_{k-1}+\bar\delta_{k-1})\in(\delta'_{k-1},\bar\delta_{k-1})$ and $a:=a_k\in\Azero$, and use the data of Step~A for $a=a_k$.

\smallskip\noindent\emph{Step B (A sub-cube $Q_\varepsilon$, an offset $b_k$, and a ceiling $\bar\delta_k$).}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Lemma~\ref{lem:grid}, applied to $\mathcal{I}:=\mathcal{I}_{k-1}$, $D_0:=D_{k-1}$, $\bar\delta:=\bar\delta_{k-1}$ and $\mathcal{B}:=\{b_2,\dots,b_{k-1}\}$ (its hypotheses are (I2) and (I3) at step $k-1$), yields $c_2,\varepsilon_1>0$ and $N_0$ such that, for every $\varepsilon=\varepsilon_1/N$ with $N\ge N_0$, there is an open cube $Q_\varepsilon\subset\mathcal{I}_{k-1}$ of side $\varepsilon$ avoiding $\mathcal{J}_d(1,\bar\delta_{k-1})$ for all $d<c_2\varepsilon^{-1}$ with $d\notin\{0,b_2,\dots,b_{k-1}\}$. Below, $\varepsilon$ takes only these values.
\item Lemma~\ref{lem:kronecker}, applied with $z_0:=z_{\mathrm{bot}}$, $t:=(t_k-t_1)\bmod T$ and $Q:=Q_\varepsilon$, yields $b_k\equiv t_k-t_1\pmod T$ with $\varepsilon^{-C_9}\le b_k\le2\varepsilon^{-C_9}$ and $z_{\mathrm{bot}}-b_k\thetat\in\frac12Q_\varepsilon$.
\item Let $L_{\mathrm{chart}}\ge1$ be a Lipschitz constant of the local chart $(\xi,\psi)\mapsto y$ at $z_{\mathrm{bot}}$ (for Euclidean norms; it is fixed once the chart is fixed), and let $U_\varepsilon:=U_0\cap B_{k_0}(z_{\mathrm{bot}},\varepsilon/(8L_{\mathrm{chart}}))$, the ball being taken in the coordinate $\xi$ around the coordinate of $z_{\mathrm{bot}}$ (or $U_\varepsilon:=\{z_{\mathrm{bot}}\}$ when $k_0=0$). Then every chart point with $\xi\in U_\varepsilon$ and $\tau<\varepsilon/(8L_{\mathrm{chart}})$ lies within distance $<\varepsilon/4$ of $z_{\mathrm{bot}}$, so its translate by $-b_k\thetat$ stays in $Q_\varepsilon$ (as $z_{\mathrm{bot}}-b_k\thetat\in\frac12Q_\varepsilon$). Set
\[
\Delta_k:=\min\big(\bar\delta_{k-1}-\underline{\delta}_k,\ c'_0R^{-\kappa b_k/m_0}\big),\qquad\bar\delta_k:=\underline{\delta}_k+\tfrac12\Delta_k,\qquad\delta'_k:=\underline{\delta}_k+\tfrac14\Delta_k,
\]
with $c'_0:=c_{\mathrm{gap}}c_-^{\kappa}$, where $c_->0$ is the constant of item~(4) below; it depends only on the data of Step~A and on $c_\star$, not on $\varepsilon$, $b_k$ or $\Delta_k$. Indeed, on the set $W_k$ below we have $\tau\ge c_-R^{-b_k/m_0}$, so by Step~A every upper resonant partner $h\in H_{\mathrm{bad}}(V_{\mathrm{bot}})\setminus\{0\}$ satisfies
\[
R^{b_k}\cdot R^hF_{(a_k+h)\bmod q_0}(y+h\thetat)\ge(1+c_{\mathrm{gap}}\tau^\kappa)R^{b_k}F_{a_k}(y)\ge(1+c'_0R^{-\kappa b_k/m_0})R^{b_k}F_{a_k}(y)>\bar\delta_kF_{a_1}(x),
\]
the last step because $R^{b_k}F_{a_k}(y)>\underline\delta_kF_{a_1}(x)$ and $(1+c'_0R^{-\kappa b_k/m_0})\underline\delta_k\ge\underline\delta_k+\Delta_k>\bar\delta_k$.
\item Define the open localized slice set
\begin{multline*}
W_k:=\Big\{x=(\xi,\tau\omega)-b_k\thetat:\ \xi\in U_\varepsilon,\ \omega\in\Omega_{\mathrm{cone}},\ 0<\tau<\tfrac{\varepsilon}{8L_{\mathrm{chart}}},\\
\underline{\delta}_kF_{a_1}(x)<R^{b_k}F_{a_k}(\xi,\tau\omega)<\delta'_kF_{a_1}(x)\Big\},
\end{multline*}
where $(\xi,\tau\omega)$ denotes the point of $\T^D$ with these chart coordinates at $z_{\mathrm{bot}}$. Then $W_k\subseteq Q_\varepsilon\cap\mathcal{J}_{b_k}(\underline{\delta}_k,\delta'_k)$. Along each fixed $(\xi,\omega)\in U_\varepsilon\times\Omega_{\mathrm{cone}}$, we have $\frac{\partial}{\partial \tau}\big(R^{b_k}F_{a_k}(\xi,\tau\omega)\big)\asymp R^{b_k/m_0}\to\infty$ in the relevant range of $\tau$, while $\big|\frac{\partial}{\partial \tau}\big(cF_{a_1}((\xi,\tau\omega)-b_k\thetat)\big)\big|=O(1)$. By the implicit function theorem, for all large $b_k$ the radial fiber is a single nonempty interval inside $[c_-R^{-b_k/m_0},c_+R^{-b_k/m_0}]$ of length $\asymp(\delta'_k-\underline{\delta}_k)R^{-b_k/m_0}$, where $c_-:=(c_\star/(2a_{\max}))^{1/m_0}$ and $c_+:=(2\sqrt R\,M_F/a_{\min})^{1/m_0}$ (here $c_\star\le F_{a_1}(x)\le M_F$ on $\mathcal{I}_1\supseteq W_k$, $1<\underline\delta_k<\delta'_k<\sqrt R$, and $\tau_0$ is small enough that $\frac12P_{m_0}\tau^{m_0}\le F_{a_k}(\xi,\tau\omega)\le2P_{m_0}\tau^{m_0}$). For $\xi\in U_\varepsilon$ let
\[
\phi(\xi):=\int_{\Omega_{\mathrm{cone}}}\int_{\{\tau>0:\ (\xi,\tau\omega)-b_k\thetat\in W_k\}}\tau^{D-k_0-1}\,d\tau\,d\omega
\]
be the volume of the normal fiber of $W_k$ over $\xi$, in polar chart coordinates ($d\omega$ is the counting measure when $D-k_0=1$, and $U_\varepsilon=\{z_{\mathrm{bot}}\}$ when $k_0=0$). Since the chart has Jacobian bounded above and below, $\mu(W_k)\asymp\int_{U_\varepsilon}\phi(\xi)\,d\xi$. Integrating over the radial fibers gives
\[
c_1(\delta'_k-\underline{\delta}_k)R^{-\frac{D-k_0}{m_0}b_k}\le\phi(\xi)\le C_1(\delta'_k-\underline{\delta}_k)R^{-\frac{D-k_0}{m_0}b_k}\qquad(\forall \xi\in U_\varepsilon),
\]
and hence $\mu(W_k)\ge c''_1\varepsilon^{k_0}R^{-\frac{D-k_0+\kappa}{m_0}b_k}$.
\end{enumerate}

\smallskip\noindent\emph{Step C (The four regimes of $d\notin\{0,b_2,\dots,b_k\}$).} Set $D_{\mathrm{tail}}:=\big\lceil\frac{2(D-k_0+\kappa)}{\alpha m_0}b_k\big\rceil+10$, where $\alpha>0$ is the exponent of Corollary~\ref{cor:decay}, taken with $\alpha\le(D-k_0)/m_0$ (the corollary remains true when $\alpha$ is decreased, if $C_L\ge1$), so that $D_{\mathrm{tail}}\ge2b_k$.

\emph{Regime 1 ($d<c_2\varepsilon^{-1}$).} Since $W_k\subseteq Q_\varepsilon$ and $\bar\delta_k<\bar\delta_{k-1}$, we have $W_k\cap\mathcal{J}_d(1,\bar\delta_k)\subseteq Q_\varepsilon\cap\mathcal{J}_d(1,\bar\delta_{k-1})=\emptyset$.

\emph{Regime 2 ($d=b_k+h$ with $h\in H_{\mathrm{bad}}(V_{\mathrm{bot}})\setminus\{0\}$).} For $x=y-b_k\thetat\in W_k$ we have $x+d\thetat=y+h\thetat$, and $(a_1+d)\bmod q_0=(a_k+h)\bmod q_0$, so $R^dF_{(a_1+d)\bmod q_0}(x+d\thetat)=R^{b_k}\cdot R^hF_{(a_k+h)\bmod q_0}(y+h\thetat)$. All comparisons of Step~A take place on the fixed cone $\Omega_{\mathrm{cone}}$, which for $k_0=0$, $D=1$ is the chosen side. By Step~A and the choices of $\bar\delta_k$ and $\bar\delta_1$, this value misses the interval $(F_{a_1}(x),\bar\delta_kF_{a_1}(x))$: partners outside $\mathcal{R}$ have ratio to $F_{a_k}$ outside $[R^{-1/2},R^{1/2}]$ (item~(2)); upper resonant partners exceed $\bar\delta_kF_{a_1}(x)$ by the choice of $c'_0$; when $q_0\ge2$, lower resonant partners stay below $F_{a_1}(x)$ since $\bar\delta_k<\bar\delta_1<c_{\mathrm{lo}}(a_k)^{-1}$; and the same holds for any $h$ for which the translate lands on $Z(F_b)\setminus Z_+(F_b)$, where $F_b\le0$ nearby (a case of item~(2) of Step~A). Hence $W_k\cap\mathcal{J}_d(1,\bar\delta_k)=\emptyset$.

\emph{Regime 3 ($c_2\varepsilon^{-1}\le d\le D_{\mathrm{tail}}$ with $h:=d-b_k\notin H_{\mathrm{bad}}(V_{\mathrm{bot}})$).} Set $b:=(a_k+h)\bmod q_0$, which we may assume lies in $\Azero$, and $t:=h\thetat\notin T_{\mathrm{bad}}(V_{\mathrm{bot}})$. Note that $|h|\le\max(D_{\mathrm{tail}},b_k)=D_{\mathrm{tail}}$, since $D_{\mathrm{tail}}\ge2b_k$ by the choice of $\alpha$. Here and below, every constant that depends on $b\in\Azero$ (the Lipschitz constant $C_3$, and the constants $c_3$, $A$ of the {\L}ojasiewicz inequality) is replaced by its maximum, or by its minimum for lower bounds, over the finitely many $b\in\Azero$. Any $x=(\xi,\tau\omega)-b_k\thetat\in W_k\cap\mathcal{J}_d(1,\bar\delta_k)$ has $x+d\thetat=(\xi,\tau\omega)+t$, $\tau\le c_+R^{-b_k/m_0}$, and $0<F_b((\xi,\tau\omega)+t)<\bar\delta_kM_FR^{-d}$, whence, by Lipschitz continuity,
\[
|F_b((\xi,0)+t)|\le C_3R^{-\min(d,b_k)/m_0}.
\]
\begin{itemize}
\item \emph{Subcase $k_0=0$} ($\xi=z_{\mathrm{bot}}$; this includes isolated zeros that change sign when $D=1$, since only $|F_b|$ is used). The nonzero trigonometric polynomial $t\mapsto F_b(z_{\mathrm{bot}}+t)$ vanishes precisely on $T_{\mathrm{bad}}(\{z_{\mathrm{bot}}\},b)\subseteq T_{\mathrm{bad}}(V_{\mathrm{bot}})$. By {\L}ojasiewicz's inequality on the compact torus $\T^D$~\cite{Lojasiewicz59} (see~\cite[Theorem~6.4]{BM88}) and Lemma~\ref{lem:stabilizer}(3),
\[
|F_b(z_{\mathrm{bot}}+t)|\ge c_3\operatorname{dist}_{\T^D}(t,T_{\mathrm{bad}})^A\ge c_3c_4^A(D_{\mathrm{tail}}+1)^{-AC_{\mathrm{Mat}}}.
\]
Since $\min(d,b_k)\ge c_2\varepsilon^{-1}$ while $D_{\mathrm{tail}}=O(\varepsilon^{-C_9})$, for all small $\varepsilon$ this exceeds $C_3R^{-\min(d,b_k)/m_0}$, so $W_k\cap\mathcal{J}_d(1,\bar\delta_k)=\emptyset$.
\item \emph{Subcase $k_0\ge1$.} Write $F_b(y)=\sum_{j=1}^r\alpha_j^{(b)}e^{i\chi_j\cdot y}$ with pairwise distinct $\chi_j\in\Z^D$, and let $y(\xi)$ denote the point $(\xi,0)$. The functions $g_t(\xi):=F_b((\xi,0)+t)$ lie in the finite-dimensional space
\[
\mathcal{V}_b:=\spn_\R\{\cos(\chi_j\cdot y(\xi)),\ \sin(\chi_j\cdot y(\xi)):\ 1\le j\le r\},
\]
of dimension at most $2r$. Expanding $F_b(y+t)=\sum_{j=1}^r\alpha_j^{(b)}e^{i\chi_j\cdot y}e^{i\chi_j\cdot t}$, the integral
\[
\Phi_b(t):=\int_{U_0}|F_b((\xi,0)+t)|^2\,d\xi=\sum_{j,j'=1}^r\Big(\alpha_j^{(b)}\overline{\alpha_{j'}^{(b)}}\int_{U_0}e^{i(\chi_j-\chi_{j'})\cdot y(\xi)}\,d\xi\Big)e^{i(\chi_j-\chi_{j'})\cdot t}
\]
is a nonnegative finite trigonometric polynomial on $\T^D$. Moreover, $\Phi_b(t)=0$ if and only if $F_b(\cdot+t)\equiv0$ on the open smooth $k_0$-dimensional patch $U_0\times\{0\}\subset V_{\mathrm{bot}}$, if and only if $V_{\mathrm{bot}}+t\subseteq Z(F_b)$ (by the identity theorem on the irreducible complexification $V_{\mathrm{bot}}^{\C}$), if and only if $t\in T_{\mathrm{bad}}(V_{\mathrm{bot}},b)$. By {\L}ojasiewicz's inequality on $\T^D$ applied to $\Phi_b$, and Lemma~\ref{lem:stabilizer}(3),
\[
\|g_t\|_{L^\infty(U_0)}\ge\sqrt{\frac{\Phi_b(t)}{\operatorname{vol}_{k_0}(U_0)}}\ge c_3\operatorname{dist}_{\T^D}\big(t,T_{\mathrm{bad}}(V_{\mathrm{bot}})\big)^A\ge c_3c_4^A(D_{\mathrm{tail}}+1)^{-AC_{\mathrm{Mat}}}.
\]
We integrate over $\xi\in U_\varepsilon$; the uniform fiber volume bounds $c_1\le\phi(\xi)/((\delta'_k-\underline{\delta}_k)R^{-\frac{D-k_0}{m_0}b_k})\le C_1$ cancel the factor $\delta'_k-\underline{\delta}_k$. Lemma~\ref{lem:sublevel} then yields
\begin{align*}
\frac{\mu(W_k\cap\mathcal{J}_d(1,\bar\delta_k))}{\mu(W_k)}&\le\frac{C_1}{c_1}\cdot\frac{\operatorname{vol}_{k_0}(\{\xi\in U_\varepsilon:\ |g_t(\xi)|\le C_3R^{-\min(d,b_k)/m_0}\})}{\operatorname{vol}_{k_0}(U_\varepsilon)}\\
&\le C_5\varepsilon^{-k_0}(D_{\mathrm{tail}})^{\beta AC_{\mathrm{Mat}}}R^{-(\beta/m_0)\min(d,b_k)}.
\end{align*}
Summing over $d\in[c_2\varepsilon^{-1},D_{\mathrm{tail}}]$, and splitting the sum at $b_k$, gives
\[
\sum_{\substack{c_2\varepsilon^{-1}\le d\le D_{\mathrm{tail}}\\d-b_k\notin H_{\mathrm{bad}}}}\frac{\mu(W_k\cap\mathcal{J}_d(1,\bar\delta_k))}{\mu(W_k)}\le C_6\varepsilon^{-k_0-C_9\beta AC_{\mathrm{Mat}}}\Big(R^{-(\beta c_2/m_0)\varepsilon^{-1}}+D_{\mathrm{tail}}R^{-(\beta/m_0)\varepsilon^{-C_9}}\Big)\xrightarrow[\varepsilon\to0^+]{}0,
\]
which is $<\frac1{10}$ for all sufficiently small $\varepsilon>0$.
\end{itemize}

\emph{Regime 4 ($d>D_{\mathrm{tail}}$).} By Corollary~\ref{cor:decay} and the choice of $D_{\mathrm{tail}}$,
\[
\frac{\sum_{d>D_{\mathrm{tail}}}\mu(\mathcal{J}_d(1,\bar\delta_k))}{\mu(W_k)}\le\frac{C'_LR^{-\alpha D_{\mathrm{tail}}}}{c''_1\varepsilon^{k_0}R^{-\frac{D-k_0+\kappa}{m_0}b_k}}\le C_7\varepsilon^{-k_0}R^{-\frac{D-k_0+\kappa}{m_0}\varepsilon^{-C_9}}\xrightarrow[\varepsilon\to0^+]{}0,
\]
which is $<\frac1{10}$ for all sufficiently small $\varepsilon>0$.

\smallskip\noindent\emph{Step D (Extraction of an open semialgebraic set).} Combining Regimes~1--4, for small $\varepsilon>0$ the good set
\[
\Omega_k:=W_k\setminus\bigcup_{d\ge1,\ d\notin\{b_2,\dots,b_k\}}\mathcal{J}_d(1,\bar\delta_k)
\]
satisfies $\mu(\Omega_k)>\frac45\mu(W_k)>0$. Choose $D_k\ge1$ such that $\sum_{d=D_k}^\infty\mu(\mathcal{J}_d(1,\bar\delta_k))<\frac1{20}\mu(\Omega_k)$, and consider the open set
\[
\widetilde{\mathcal{I}}_k:=W_k\setminus\bigcup_{\substack{1\le d<D_k\\d\notin\{b_2,\dots,b_k\}}}\overline{\mathcal{J}_d(1,\bar\delta_k)},
\]
which is open, since the closures of finitely many sets are removed from the open set $W_k$, and satisfies $\mu(\widetilde{\mathcal{I}}_k)\ge\mu(\Omega_k)>0$, since $\mu(\partial\mathcal{J}_d)=0$. By inner regularity of Haar measure on open subsets of $\T^D$, choose a finite union of open coordinate boxes $\mathcal{I}_k\subseteq\widetilde{\mathcal{I}}_k$ with $\mu(\mathcal{I}_k)\ge\frac9{10}\mu(\widetilde{\mathcal{I}}_k)\ge\frac9{10}\mu(\Omega_k)>0$. Then $\mathcal{I}_k$ is open, semialgebraic and Jordan measurable, it satisfies
\[
\sum_{d=D_k,\ d\notin\{b_2,\dots,b_k\}}^\infty\mu(\mathcal{J}_d(1,\bar\delta_k))<\tfrac1{20}\mu(\Omega_k)<\tfrac1{10}\mu(\mathcal{I}_k),
\]
and it inherits (I1)--(I3) at step $k$: (I1) for $j<k$ from $\mathcal{I}_k\subseteq\mathcal{I}_{k-1}$ and for $j=k$ from the definition of $W_k$; (I2) from Regime~1 and the definition of $\widetilde{\mathcal{I}}_k$; (I3) from the last display.

Completing the induction at $k=\ell$, we set $\mathcal{I}:=\mathcal{I}_\ell$, $D_0:=D_\ell$, $\delta_j:=\delta'_j$ for $2\le j\le\ell-1$, and $\delta_\ell:=\bar\delta_\ell$. Then $1<\delta_2<\cdots<\delta_\ell<\sqrt R$, and conditions~(a)--(d) of Theorem~\ref{thm:averaging} hold.
\end{proof}

\subsection{Proof of the main results for connected groups}\label{ss:proofs-connected}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main-cases}(3)(a)}]
Assume that $\Apos=\emptyset$, $\Azero\ne\emptyset$ and $q_0=1$. For all $\ell$, $T$ and $t_1,\dots,t_\ell$ as in (DPR), Theorem~\ref{thm:pattern} provides data satisfying conditions~(a)--(d) of Theorem~\ref{thm:averaging}, and Theorem~\ref{thm:averaging} then proves (DPR) for every $N\ge1$ (the condition $n_1\ge N$ only weakens as $N$ decreases). By the reduction of Section~\ref{ss:reduction}, every finite word over $S_M$ occurs infinitely often in $\langle p_m\bmod M\rangle_{m=0}^\infty$ for every $M\ge2$, and $S_M$ and $N_M$ are computable by Lemma~\ref{lem:order}(3). So $\langle p_m\rangle_{m=0}^\infty$ is effectively prodisjunctive, and $\MSO(\N;{<},P_u)$ is decidable.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main-connected}}]
If $R\le1$, Remark~\ref{rem:Rle1} applies, so assume $R>1$ and $q_0=1$. Then $\langle u_n\rangle$ and $\langle-u_n\rangle$ share the same connected dominant unit group $\Ggam=\Tzero\cong\T^D$, so each of them falls into case~(1), (2) or~(3)(a) of Theorem~\ref{thm:main-cases}. Thus both $\MSO(\N;{<},P_u)$ and $\MSO(\N;{<},P_{-u})$ are decidable. The structure $\langle\Z;0,{<},R_u\rangle$ is the ordered sum of $\langle\Z_{<0};{<},R_u\cap\Z_{<0}\rangle$, which is order-anti-isomorphic to $\langle\N_{>0};{<},P_{-u}\cap\N_{>0}\rangle$, and $\langle\N;{<},P_u\rangle$. Shelah's composition method~\cite{Shelah75} (see~\cite{Thomas97}), applied as in the proof of~\cite[Corollary~2]{NO25}, yields decidability of $\MSO(\Z;0,{<},R_u)$.
\end{proof}

\section{Disconnected dominant groups}\label{sec:disconnected}

In this section $q_0\ge2$, $\Apos=\emptyset$ and $\Azero\ne\emptyset$, and $u$ has no lower resonant partner (Definition~\ref{def:nolowerpartner}). We explain how condition~(ii) of that definition can be checked, and prove Theorem~\ref{thm:main-cases}(3)(b).

\begin{remark}[Checking condition~(ii) for given data]\label{rem:checkable}
Given semialgebraic data $V_0$, $z_*$, $U_*$, $\Omega_*$ and a Nash chart~\cite[Chapter~8]{BCR98}, condition~(ii) of Definition~\ref{def:nolowerpartner} can be checked effectively. The relevant $h$ form a finite set, by Lemma~\ref{lem:stabilizer}(2); an $h$ with $(a+h)\bmod q_0\in\Aneg$ cannot qualify, since then $G_h\le0$ while $P_{m_0}>0$ on $U_*\times\Omega_*$. This finite set is computable, since by Lemma~\ref{lem:stabilizer}(1) the condition $h\thetat\in t_j+H_0$ is a multiplicative relation among algebraic numbers, which is decidable by Masser's theorem~\cite{Masser88}. For each such $h$, the remaining conditions are first-order over $\Ralg$ and are decided by Tarski--Seidenberg~\cite{Tarski51,Seidenberg54}. Hypothesis~(b) is moreover semi-decidable: some procedure halts on $u$ if and only if $u$ has no lower resonant partner. Condition~(i) is decidable by Tarski--Seidenberg, since the dimension of a semialgebraic set is the largest $k$ for which some coordinate projection of it to $\R^k$ has nonempty interior~\cite[Chapter~2]{BCR98}, a first-order property over $\Ralg$. If condition~(ii) holds with some data, it also holds with data of a special form. Shrinking $U_*$ and $\Omega_*$ preserves it, and so does recentring the chart at a point of $V_0$ near $z_*$; real algebraic points are dense in $V_0$. Replacing the chart by another analytic chart with $V_0=\{\psi=0\}$ also preserves it, after $\Omega_*$ is replaced by a smaller cone: the change of chart acts on the normal variable as $\psi\mapsto A(\xi)\psi+O(|\psi|^2)$ with $A(\xi)$ invertible, which preserves $m_0$, the sign of the leading normal part, and the condition ``same leading normal part''. (This condition does not depend on $U_*$ and $\Omega_*$, since leading normal parts are analytic in $\xi$ and polynomial in $\omega$.) Hence it suffices to search over the irreducible $k_0$-dimensional components $V_0$ of $Z(F_a)$ (finitely many~\cite{BCR98}, and computable), real algebraic points $z_*$, Nash charts at $z_*$ in which $V_0$ is a graph over coordinates, and balls $U_*$ and cones $\Omega_*$ with rational centres and radii. These data can be enumerated, and each candidate is checked as above. We do not know whether hypothesis~(b) is decidable.
\end{remark}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main-cases}(3)(b)}]
Assume that $q_0\ge2$, $\Apos=\emptyset$, $\Azero\ne\emptyset$, and that $u$ has no lower resonant partner. The following parts of Sections~\ref{sec:growth} and~\ref{sec:zero} hold for every $q_0$ and apply unchanged: Lemma~\ref{lem:order}, the reduction of Section~\ref{ss:reduction} to (DPR), Theorem~\ref{thm:averaging}, Lemmas~\ref{lem:sublevel}, \ref{lem:kronecker} and~\ref{lem:grid}, and Corollary~\ref{cor:decay}. Condition~(i) of Definition~\ref{def:nolowerpartner} is the hypothesis of Lemma~\ref{lem:stabilizer} for $q_0\ge2$; so $H_{\mathrm{bad}}(V_0)$ is finite and the separation bound of Lemma~\ref{lem:stabilizer}(3) holds. The proof of Theorem~\ref{thm:pattern} is written for both cases $q_0=1$ and $q_0\ge2$. Condition~(ii) enters it at three places:
\begin{itemize}
\item in Step~A, where the data $V_0$, $z_*$, the chart and $\Omega_*$ of Definition~\ref{def:nolowerpartner} are used, and where it shows that every resonant partner with the same leading normal part lies above $F_a$, so that each lower resonant partner satisfies $P_{m_0}^{(j)}/P_{m_0}\le c_{\mathrm{lo}}(a)<1$;
\item in the base case, where $\bar\delta_1$ is chosen below $c_{\mathrm{lo}}(a)^{-1}$ for every $a\in\Azero$;
\item in Regime~2 of Step~C, where the lower resonant partners are shown to stay below $F_{a_1}(x)$.
\end{itemize}
For $q_0=1$ these three uses are replaced by the shift to the bottom partner $V_{\mathrm{bot}}$ in Step~A, which makes every other partner in $\mathcal{R}$ lie above it; the remaining partners are excluded by item~(2) of Step~A. With Theorem~\ref{thm:pattern} in hand, the argument of the proof of Theorem~\ref{thm:main-cases}(3)(a) applies unchanged: (DPR) holds for every $N\ge1$, $\langle p_m\rangle$ is effectively prodisjunctive, and $\MSO(\N;{<},P_u)$ is decidable.
\end{proof}

\section{At most three dominant roots}\label{sec:r3}

We prove Theorem~\ref{thm:main-r3}. This proof does not use~\cite{Alp}: Theorem~\ref{thm:growth} holds for $r\le3$ by Proposition~\ref{prop:classical}, and the rest of the argument uses Theorem~\ref{thm:growth} and classical tools only. The first step lists the cells of Figure~\ref{fig:before-after} that cannot occur.

\begin{remark}[Cells of Figure~\ref{fig:before-after} that cannot occur]\label{rem:cannotoccur}
Since $u$ is real, the complex conjugate of a dominant root is again a dominant root, with the conjugate coefficient; in particular the coefficient of a real dominant root is real. Non-degeneracy excludes that $R$ and $-R$ are both dominant roots, since their ratio is $-1$. Recall that $F_a$ takes on $\T^D$ exactly the values of $F$ on the coset $\gamma^a\Tzero$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $r=1$, the dominant root is $R$ or $-R$, so $\Ggam\subseteq\{1,-1\}$ and each $F_a$ is a nonzero constant. Every component is positive or negative; there is no zero-reaching component.
\item If $r=2$, the dominant roots are therefore $Re^{\pm i\theta_0}$, and $e^{i\theta_0}$ is not a root of unity, because $e^{2i\theta_0}$ is their ratio. The closure of $\{(e^{in\theta_0},e^{-in\theta_0}):\ n\ge0\}$ is the circle $\{(z,\bar z):\ |z|=1\}$, so $\Ggam$ is connected.
\item If $r=3$, the dominant roots are one real root, $R$ or $-R$, and $Re^{\pm i\theta_0}$, with $e^{i\theta_0}$ not a root of unity; their coefficients are $\alpha_1\in\R\setminus\{0\}$ and $\alpha_2,\overline{\alpha_2}$. If the real root is $R$, then $\Ggam=\{1\}\times\{(z,\bar z):\ |z|=1\}$ is connected, with $D=1$. If it is $-R$, the even powers of $\gamma$ are dense in $\{1\}\times\{(z,\bar z):|z|=1\}$, so $\Ggam=\{1,-1\}\times\{(z,\bar z):|z|=1\}$ and $q_0=2$. The set of values of $F_a$ is then
\[
\big\{(-1)^a\alpha_1+2\operatorname{Re}(\alpha_2z):\ |z|=1\big\}=\big[(-1)^a\alpha_1-2|\alpha_2|,\ (-1)^a\alpha_1+2|\alpha_2|\big]\qquad(a\in\{0,1\}).
\]
So the component $a$ is positive exactly when $(-1)^a\alpha_1>2|\alpha_2|$, and then $\max F_{1-a}=2|\alpha_2|-|\alpha_1|<0$: the other component is negative. A positive and a zero-reaching component therefore never occur together when $r=3$.
\item If $r$ is even, no dominant root is real. Each character $z\mapsto z_j$ is then nontrivial on $\Tzero$, since $\gamma_j$ is not a root of unity (otherwise the ratio $\overline{\lambda_j}/\lambda_j=\gamma_j^{-2}$ of two dominant roots would be one), so every $F_a$ has mean $0$ on $\T^D$; being nonzero, it takes negative values. So there is no positive component. Together with~(1) and~(3), a positive and a zero-reaching component occur together only for odd $r\ge5$, as in Example~\ref{ex:order5}, where $r=5$.
\end{enumerate}
\end{remark}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main-r3}}]
If $R\le1$, Remark~\ref{rem:Rle1} applies, and if $\Ggam$ is connected, the argument of Section~\ref{ss:proofs-connected} applies, with Proposition~\ref{prop:classical} in place of Theorem~\ref{thm:growth}. So let $R>1$, let $\Ggam$ be disconnected, and let $r\le3$. By Remark~\ref{rem:cannotoccur}, either $r=1$ with dominant root $-R$, or $r=3$ with dominant roots $-R$ and $Re^{\pm i\theta_0}$. In the second case $D=1$, $q_0=2$, and $F_a(x)=(-1)^a\alpha_1+2|\alpha_2|\cos(x+c_a)$ for $a\in\{0,1\}$, with constants $c_0,c_1\in\R$.

If $r=1$, then $F_0=\alpha_1$ and $F_1=-\alpha_1$ are nonzero constants of opposite signs, and Theorem~\ref{thm:main-cases}(2) applies. Let $r=3$. If $|\alpha_1|>2|\alpha_2|$, one component is positive and the other negative (Remark~\ref{rem:cannotoccur}(3)), and Theorem~\ref{thm:main-cases}(2) applies. Otherwise $\Apos=\emptyset$ and $\Azero\ne\emptyset$, and we check the hypothesis of Theorem~\ref{thm:main-cases}(3)(b). Condition~(i) of Definition~\ref{def:nolowerpartner} holds because $D=1$ (Remark~\ref{rem:uniformdim}). For condition~(ii), for each $a\in\Azero$ take for $V_0$ a zero $z_0\in Z_+(F_a)$ of $F_a$, the coordinate $x-z_0$ as chart, and for $\Omega_*$ a side on which the leading term of $F_a$ at $z_0$ is positive.
\begin{itemize}
\item If $|\alpha_1|<2|\alpha_2|$, both components reach zero. At every zero $x$ of $F_b$ ($b\in\{0,1\}$) we have $\cos(x+c_b)=-(-1)^b\alpha_1/(2|\alpha_2|)\in(-1,1)$, so the zero is simple and $|F_b'(x)|=(4|\alpha_2|^2-\alpha_1^2)^{1/2}=:s>0$, the same number for both components. Let $h\ne0$ with $z_0+h\thetat\in Z(F_{(a+h)\bmod2})$. Then $G_h(z_0+\tau\omega)=R^hF'_{(a+h)\bmod2}(z_0+h\thetat)\,\omega\tau+O(\tau^2)$, and its leading coefficient has modulus $R^hs\ne s$, while the leading coefficient of $F_a$ at $z_0$ has modulus $s$. So no such $h$ has the same leading normal part as $F_a$, and condition~(ii) holds.
\item If $|\alpha_1|=2|\alpha_2|$, one component $b$ has $\max F_b=0$, so $b\in\Aneg$; the other component $a$ has a single zero $z_0$, which is a double zero. For odd $h$ we have $G_h\le0$, so its leading normal part is not the positive $P_{m_0}$. For even $h$, the condition $z_0+h\thetat\in Z(F_a)=\{z_0\}$ forces $\frac h2\theta=h\thetat=0$ in $\T^1$, so $h=0$, since $\theta/(2\pi)$ is irrational. So condition~(ii) holds.
\end{itemize}
Theorem~\ref{thm:main-cases}(3)(b) then applies. So in every case above $\MSO(\N;{<},P_u)$ is decidable. The sequence $-u$ has the same dominant roots and the negated coefficients, so it falls into the same case, and $\MSO(\N;{<},P_{-u})$ is decidable as well. The composition argument in the proof for connected $\Ggam$ then gives decidability of $\MSO(\Z;0,{<},R_u)$.
\end{proof}

\section{Limits of the method}\label{sec:limits}

In this section $q_0\ge2$ and both $\Apos$ and $\Azero$ are nonempty: some components stay positive and some reach zero. We give the examples of Proposition~\ref{prop:limits} and then prove it.

\begin{example}[An order-$5$ mixed witness]\label{ex:order5}
Consider the order-$5$ simple integer LRS
\[
u_n:=5(-25)^n+4\operatorname{Re}\big((15+20i)^n\big)+2\operatorname{Re}\big((-7+24i)^n\big),
\]
with characteristic polynomial $(X+25)(X^2-30X+625)(X^2+14X+625)\in\Z[X]$. Its roots are $-25$, $25e^{\pm i\varphi}$ and $25e^{\pm2i\varphi}$ with $e^{i\varphi}=\frac{3+4i}5$; all of them have modulus $25$, all pairwise ratios are not roots of unity, and $D=1$, $q_0=2$. On even indices ($a=0$),
\[
F_0(x)=5+4\cos x+2\cos(2x)=(2\cos x+1)^2+2\in[2,11],
\]
so $\Apos=\{0\}$. On odd indices ($a=1$),
\[
F_1(x)=(2\cos x+1)^2-8\in[-8,1],
\]
so $\Azero=\{1\}$.
\end{example}

\begin{lemma}\label{lem:minimal5}
No non-degenerate simple integer LRS of order $k\le4$ has both $\Apos\ne\emptyset$ and $\Azero\ne\emptyset$.
\end{lemma}

\begin{proof}
Here $r\le k\le4$, so this follows from Remark~\ref{rem:cannotoccur}(1), (3) and~(4).
\end{proof}

\begin{example}[Failure of prodisjunctivity at $D=2$]\label{ex:D2}
Here $q_0=2$, there are $r=7$ dominant roots, and the order is $k=8$. Set $R=6500$ and
\[
\gamma_0=1,\quad\gamma_1=\tfrac{3+4i}5=\tfrac{2+i}{2-i},\quad\gamma_2=\tfrac{5+12i}{13}=\tfrac{3+2i}{3-2i},\quad\gamma_3=-(\gamma_1\gamma_2)^{-1}=\tfrac{33+56i}{65}=-\tfrac{(2-i)(3-2i)}{(2+i)(3+2i)},
\]
with $\lambda_j=R\gamma_j\in4\Z[i]$. The valuation pairs $(v_{2+i},v_{3+2i})$ of the seven dominant unit roots $\gamma_0,\gamma_j,\overline{\gamma_j}$ are $(0,0)$, $(\pm1,0)$, $(0,\pm1)$, $(\mp1,\mp1)$. They are pairwise distinct, so the LRS below is non-degenerate, with the single torsion relation $\gamma_1\gamma_2\gamma_3=-1$; thus $D=2$ and $q_0=2$. Define
\[
u_n:=599\cdot6500^n+100\sum_{j=1}^3\big(\lambda_j^n+\overline{\lambda_j}^n\big)+(-1)^n\qquad(n\ge0).
\]
Then $u_0=1200\equiv0\pmod4$, $u_1=599\cdot6500+200(3900+2500+3300)-1=5{,}833{,}499\equiv3\pmod4$, and for all $k\ge1$, $u_{2k}\equiv1\pmod4$ and $u_{2k+1}\equiv3\pmod4$. Write $v_n=6500^nF_{n\bmod2}(\alpha,\beta)$, where $\alpha$ and $\beta$ are the arguments of $\gamma_1^n$ and $\gamma_2^n$:
\begin{itemize}
\item $F_0(\alpha,\beta)=599+200(\cos\alpha+\cos\beta+\cos(\alpha+\beta))\in[299,1199]$, via $|e^{i\alpha}+e^{-i\beta}+1|^2\ge0$; so $0\in\Apos$;
\item $F_1(\alpha,\beta)=599+200(\cos\alpha+\cos\beta-\cos(\alpha+\beta))\in[-1,899]$, with $F_1(\pi,\pi)=-1<0<899=F_1(\frac\pi3,\frac\pi3)$; so $1\in\Azero$, and $S_4=\{1,3\}$.
\end{itemize}
For all $k\ge1$, $u_{2k}\in[298R^{2k},1200R^{2k}]$ and $u_{2k+2}\ge298R^{2k+2}>u_{2k}$, so the even terms are strictly increasing in index order. Hence any occurrence of $\langle1,1,1\rangle$ in $\langle p_m\bmod4\rangle$ must come from $u_{2k}<u_{2k+2}<u_{2k+4}$ ($k\ge1$) with neither $u_{2k+1}$ nor $u_{2k+3}$ in $(u_{2k},u_{2k+4})$. Since $u_{2k+1}\le899R^{2k+1}<u_{2k+2}$, avoiding $(u_{2k},u_{2k+2})$ requires $u_{2k+1}\le u_{2k}$. As $u_{2k+1}=R^{2k+1}F_1(\alpha,\beta)-1$ and $u_{2k}=R^{2k}F_0+1\le1199R^{2k}+1$, this gives
\[
F_1(\alpha,\beta)\le\frac{1199R^{2k}+2}{R^{2k+1}}\le\frac{1200}{6500}<0.2
\]
(the additive $\pm1$ from the term $(-1)^n$ is absorbed because $2\le R^{2k}$). This forces $\cos\alpha+\cos\beta-\cos(\alpha+\beta)\le-2.994$, hence $\cos\alpha\le-0.994$ and $|\alpha-\pi|_{2\pi}<0.11$. Stepping forward by $2$ shifts $\alpha\mapsto\alpha':=\alpha+2\arg(\gamma_1)$. Since $\gamma_1^2=\frac{-7+24i}{25}$, we have $\cos(\pi+2\arg\gamma_1)=\frac7{25}=0.28$, so $\cos\alpha'>0.28-0.11=0.17$ and $F_1(\alpha',\beta')>599+200(0.17-2)=233>0.2$, forcing $u_{2k+2}<u_{2k+3}<u_{2k+4}$. Thus $\langle1,1,1\rangle$ never occurs in $\langle p_m\bmod4\rangle_{m=0}^\infty$.
\end{example}

\begin{example}[Failure of prodisjunctivity at $D=1$]\label{ex:D1}
Here again $q_0=2$, $r=7$ and $k=8$. Set $R=5000$ and
\[
\gamma_0=1,\quad\gamma_1=\tfrac{3+4i}5,\quad\gamma_2=\gamma_1^2=\tfrac{-7+24i}{25},\quad\gamma_3=-\gamma_1^3=\tfrac{117-44i}{125},
\]
with $\lambda_j=R\gamma_j\in40\Z[i]$. The valuations $v_{2+i}(\gamma_j)\in\{0,\pm1,\pm2,\pm3\}$ of the seven dominant unit roots are pairwise distinct, so the LRS below is non-degenerate, with $D=1$ and $q_0=2$. Define
\[
u_n:=203\cdot5000^n+50\sum_{j=1}^3\big(\lambda_j^n+\overline{\lambda_j}^n\big)+(-1)^n\qquad(n\ge0).
\]
Then $u_0=504\equiv0\pmod4$, $u_1=203\cdot5000+100(3000-1400+4680)-1=1{,}642{,}999\equiv3\pmod4$, $u_{2k}\equiv1\pmod4$ for $k\ge1$, and $u_{2k+1}\equiv3\pmod4$ for $k\ge0$. Write $x$ for the argument of $\gamma_1^n$ and $t=\cos x$:
\begin{itemize}
\item $F_0(x)=203+100(4t^3+2t^2-2t-1)$ attains its minimum on $[-1,1]$ at $t_+=\frac{-1+\sqrt7}6\approx0.27429$, where $4t_+^3+2t_+^2-2t_+-1\approx-1.3156$; this gives $F_0(x)\in[71.44,503]$, so $0\in\Apos$;
\item $F_1(x)=203+100(-4t^3+2t^2+4t-1)$ attains its minimum on $[-1,1]$ at $t_*=\frac{1-\sqrt{13}}6\approx-0.43426$, where $-4t_*^3+2t_*^2+4t_*-1\approx-2.0323$; this gives $F_1(\arccos t_*)\approx-0.23<0<303=F_1(0)$ and $\max F_1\approx347$, so $1\in\Azero$ and $S_4=\{1,3\}$.
\end{itemize}
For $k\ge1$, $u_{2k}\in[71R^{2k},504R^{2k}]$ and $u_{2k+1}\le348R^{2k+1}<71R^{2k+2}\le u_{2k+2}$. For $u_{2k+1}$ to miss $(u_{2k},u_{2k+2})$, we must have $u_{2k+1}\le u_{2k}$. As $u_{2k+1}=R^{2k+1}F_1(x)-1$ and $u_{2k}=R^{2k}F_0+1\le503R^{2k}+1$, this gives
\[
F_1(x)\le\frac{503R^{2k}+2}{R^{2k+1}}\le\frac{504}{5000}<0.11
\]
(the additive $\pm1$ is absorbed because $2\le R^{2k}$). This forces $-4t^3+2t^2+4t-1\le-2.0289$, which restricts $t$ to $(-0.47,-0.40)$ (the values at the endpoints are $-2.0229$ at $t=-0.47$ and $-2.0240$ at $t=-0.40$, both $>-2.0289$), that is, $x\in\pm(1.982,2.061)$. Shifting by $2\arg(\gamma_1)=\arccos(-7/25)\approx1.8546$ maps $(1.982,2.061)$ into $(3.836,3.916)$, where $\cos x'\in(-0.77,-0.71)$ and $F_1(x')>60>0.11$, and maps $(-2.061,-1.982)$ into $(-0.207,-0.127)$, where $\cos x'>0.97$ and $F_1(x')>290>0.11$. Thus $u_{2k+2}<u_{2k+3}<u_{2k+4}$ whenever $u_{2k+1}\notin(u_{2k},u_{2k+2})$, so $\langle1,1,1\rangle$ never occurs in $\langle p_m\bmod4\rangle_{m=0}^\infty$, already at $D=1$.
\end{example}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:limits}}]
(1) Example~\ref{ex:order5} is a non-degenerate simple integer LRS of order $5$ with $D=1$, $q_0=2$, $\Apos=\{0\}$ and $\Azero=\{1\}$. By Lemma~\ref{lem:minimal5}, no such witness exists at order $k\le4$.

(2) Examples~\ref{ex:D2} and~\ref{ex:D1} are non-degenerate simple integer LRS of order $k=8$ with $r=7$ dominant roots and $q_0=2$, at $D=2$ and $D=1$ respectively. In both, $S_4=\{1,3\}$ and the word $\langle1,1,1\rangle\in S_4^3$ never occurs in $\langle p_m\bmod4\rangle_{m=0}^\infty$, so $\langle p_m\rangle$ is not prodisjunctive.
\end{proof}

\section{Discussion}\label{sec:discussion}

\emph{Mixed components.} When $\Ggam$ is disconnected and has a positive and a zero-reaching component, Proposition~\ref{prop:limits}(2) shows that the increasing enumeration of $P_u$ need not be prodisjunctive, so the route of Section~\ref{sec:zero} does not apply. This does not show that $\MSO(\N;{<},P_u)$ is undecidable for these sequences: the blocks that never occur might be described by a finite automaton, as in the effectively almost-periodic case.

\emph{Zero-reaching components of a disconnected group.} Without hypothesis (b), the zero sets of the zero-reaching components may differ in dimension, or a zero-reaching component may have a resonant partner, on any component, that agrees with it to leading order near the zero locus and lies below it. By the proof in Section~\ref{sec:r3}, this can happen only with at least four dominant roots, and we know no explicit example of a lower resonant partner (Section~\ref{ss:hypothesis}). We do not know whether the method extends to this case.

\emph{Repeated and degenerate roots.} We assume $u$ simple and non-degenerate. A degenerate recurrence splits into non-degenerate subsequences along residue classes, but $P_u$ is then a union of value sets whose interleaving is not controlled by our arguments. Repeated dominant roots add polynomial factors to the dominant part, which change the sorting of values near the zero locus.

\emph{Sign words.} The sign word $(\sgn u_n)_{n\ge0}$ is indexed by $n$, whereas $P_u$ lists the values of $u$ in increasing order, so results on sign words do not by themselves decide $\MSO(\N;{<},P_u)$. Vahanwala~\cite[Theorem~6]{Vahanwala26} showed that the sign word is effectively almost-periodic when $u$ has a single real dominant root, two dominant roots whose ratio is not a root of unity, three simple dominant roots such that the ratio of the complex conjugate pair is not a root of unity, or order at most~$4$.

\emph{Complexity.} We have not analysed the complexity of our procedures. The thresholds of Section~\ref{sec:growth} are explicit: for $r\le3$ they come from Matveev's bound (Proposition~\ref{prop:classical}); in general they come from the bound $\SB$ of Theorem~\ref{thm:subspace}, Voutier's bound and Liouville's inequality, which makes them very large; every other threshold is computable.

We collect these questions.

\needspace{6\baselineskip}
\begin{question}\label{q:open}\mbox{}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For the sequences of order $8$ in Proposition~\ref{prop:limits}(2), is $\MSO(\N;{<},P_u)$ decidable?
\item Is $\MSO(\N;{<},P_u)$ decidable for every non-degenerate simple integer linear recurrence with no positive and at least one zero-reaching component?
\end{enumerate}
\end{question}

\appendix

\section{Proofs of the analytic lemmas}\label{app:lemmas}

In this appendix we prove Lemmas~\ref{lem:sublevel}, \ref{lem:kronecker}, \ref{lem:grid} and~\ref{lem:stabilizer}, and Corollary~\ref{cor:decay}. The standing assumptions of Section~\ref{sec:zero} are in force.

\subsection{Sublevel sets}

\begin{proof}[Proof of Lemma~\textup{\ref{lem:sublevel}}]
We normalize to the compact unit sphere $\mathcal{S}:=\{g\in\mathcal{V}:\ \|g\|_{L^\infty(U_0)}=1\}$. By real-analyticity on the connected compact set $U_0$, each $g_0\in\mathcal{S}$ satisfies $\max_{|\alpha|\le M(g_0)}|\partial^\alpha g_0(\xi)|\ge2\eta(g_0)>0$ on $U_0$, for some $M(g_0)\in\N$ and $\eta(g_0)>0$. By the equivalence of norms on the finite-dimensional space $\mathcal{V}$ and the compactness of $\mathcal{S}$, there exist uniform $M\ge1$, $\eta>0$ and $B>0$ such that every $g\in\mathcal{S}$ satisfies $\max_{|\alpha|\le M}|\partial^\alpha g(\xi)|\ge\eta$ and $\|g\|_{C^{M+1}(U_0)}\le B$ on $U_0$.

For each $0\le m\le M$, fix finitely many unit vectors $v_1,\dots,v_{K_m}\in S^{k_0-1}$ whose $m$-th symmetric tensor powers span $\mathrm{Sym}^m(\R^{k_0})$. Then at every $\xi\in U_0$ and for every $g\in\mathcal{S}$, some pair $(m,j)$ satisfies $|(v_j\cdot\nabla)^mg(\xi)|\ge c_0\eta>0$. Subdividing $U_0$ into finitely many cubes $Q$ of side $\frac{c_0\eta}{4k_0B}$, on each cube $Q$ a single directional derivative satisfies $|(v_j\cdot\nabla)^mg|\ge c:=\frac12c_0\eta$ everywhere on $Q$.

Along any segment $I\subset Q$ in the direction $v_j$, let $f(t):=g(\xi_0+tv_j)$ satisfy $|f^{(m)}|\ge c$ on $I$, and let $E:=\{t\in I:\ |f(t)|\le\zeta\}$. If $m=0$, then $E=\emptyset$ for $\zeta<c$. If $m\ge1$ and $|E|>0$, partition $E$ monotonically into $2m+1$ subsets $E_1,\dots,E_{2m+1}$ of equal measure $\frac{|E|}{2m+1}$, and pick one point $t_i\in E_{2i+1}$ for $i=0,1,\dots,m$. Then $t_0<t_1<\cdots<t_m$ are $m+1$ points of $E$ with $t_{i+1}-t_i\ge\frac{|E|}{2m+1}$. By the mean value theorem for $m$-th divided differences (iterated Rolle's theorem), there exists $t_*\in(t_0,t_m)$ with
\[
\frac c{m!}\le\frac{|f^{(m)}(t_*)|}{m!}=\Big|\sum_{i=0}^m\frac{f(t_i)}{\prod_{l\ne i}(t_i-t_l)}\Big|\le(m+1)(2m+1)^m\zeta|E|^{-m},
\]
which yields $|E|\le C_m(\zeta/c)^{1/m}\le C'_M\zeta^{1/M}$ for $\zeta\le1$; the bound is trivial for $\zeta>1$. Applying Fubini's theorem over the hyperplane orthogonal to $v_j$, and summing over the finitely many cubes $Q$, completes the proof.
\end{proof}

\begin{proof}[Proof of Corollary~\textup{\ref{cor:decay}}]
Applying Lemma~\ref{lem:sublevel} to the one-dimensional spaces $\R\cdot F_a$, $a\in\Azero$, on finitely many charts covering $\T^D$, yields $C_L>0$ and $\alpha>0$ such that $\mu(\{y\in\T^D:\ |F_a(y)|\le\zeta\})\le C_L\zeta^\alpha$ for all $a\in\Azero$ and $\zeta>0$. If $x\in\mathcal{J}_d(1,\bar\delta)$, then $b:=(a_1+d)\bmod q_0\in\Azero$ (otherwise $\mathcal{J}_d(1,\bar\delta)=\emptyset$) and $0<F_b(x+d\thetat)<\bar\delta F_{a_1}(x)R^{-d}\le\bar\delta M_FR^{-d}$. By the translation invariance of $\mu$, for all $d\ge1$ and $1<\bar\delta<\sqrt R$,
\[
\mu(\mathcal{J}_d(1,\bar\delta))\le C_L(\bar\delta M_F)^\alpha R^{-\alpha d}.\qedhere
\]
\end{proof}

\subsection{Effective Kronecker equidistribution}

\begin{proof}[Proof of Lemma~\textup{\ref{lem:kronecker}}]
Write $b=kT+t$. Since $q_0\mid T$ and $\overline{\langle q_0\thetat\rangle}=\T^D$, the numbers $\omega_j=e^{i(T\thetat)_j}\in\Qbar^\times\cap S^1$ ($1\le j\le D$) are multiplicatively independent. For every $m\in\Z^D\setminus\{0\}$, Matveev's explicit form of Baker's theorem~\cite{Matveev00} yields
\[
|e^{im\cdot(T\thetat)}-1|>c_{\mathrm{K}}(1+\|m\|_\infty)^{-C_{\mathrm{K}}}
\]
with a constant $c_{\mathrm{K}}\in(0,1]$ that depends on the data. Since $\sum_{|m_j|\le H}\max(1,|m_j|)^{-1}\le1+2(1+\log H)\le3\log(eH)$ for all $H\ge1$, the Erd\H{o}s--Tur\'an--Koksma inequality on $\T^D$~\cite{KN74} bounds the discrepancy $D_N^*$, over all axis-parallel boxes, of the points $\{(z_0-t\thetat)-k(T\thetat):\ K_0\le k<K_0+N\}$ by
\[
D_N^*\le C_D\Big(\frac1H+\sum_{0<\|m\|_\infty\le H}\frac2{r(m)\,N\,|e^{im\cdot(T\thetat)}-1|}\Big)\le C_D\Big(\frac1H+\frac{2(1+H)^{C_{\mathrm{K}}}(3\log(eH))^D}{c_{\mathrm{K}}\,N}\Big),
\]
where $r(m):=\prod_{j=1}^D\max(1,|m_j|)$. Setting $H:=\lfloor N^{1/(C_{\mathrm{K}}+2)}\rfloor$ gives $D_N^*\le C'_DN^{-\varrho}$ with $\varrho:=(C_{\mathrm{K}}+3)^{-1}$; the constant $C'_D$ absorbs $c_{\mathrm{K}}^{-1}$. Take $C_9:=D/\varrho+2$, $K_0:=\lceil\varepsilon^{-C_9}/T\rceil$ and $N:=\lfloor\frac12\varepsilon^{-C_9}/T\rfloor$. Then
\[
2^DD_N^*<\frac12\Big(\frac\varepsilon{4\pi}\Big)^D=\frac12\mu\big(\tfrac12Q\big)
\]
for all small $\varepsilon$. Here the factor $2^D$ covers the at most $2^D$ axis-parallel sub-boxes into which $\frac12Q$ may wrap on $\T^D=(\R/2\pi\Z)^D$, and $\frac12Q$ has side $\varepsilon/2$ and normalized measure $(\varepsilon/(4\pi))^D$. This yields $k\in[K_0,K_0+N)$ with $b=kT+t\in[\varepsilon^{-C_9},2\varepsilon^{-C_9}]$ and $z_0-b\thetat\in\frac12Q$.
\end{proof}

\subsection{Clean sub-cubes}

\begin{proof}[Proof of Lemma~\textup{\ref{lem:grid}}]
Let $\Omega:=\mathcal{I}\setminus\bigcup_{d\ge D_0,\,d\notin\mathcal{B}}\mathcal{J}_d(1,\bar\delta)$, so that $\mu(\Omega)>\frac9{10}\mu(\mathcal{I})>0$. Pick $D'_0\ge D_0$ with $\sum_{d\ge D'_0}\mu(\mathcal{J}_d(1,\bar\delta))<\frac1{100}\mu(\Omega)$, and set
\[
\mathcal{I}':=\mathcal{I}\setminus\bigcup_{D_0\le d<D'_0,\ d\notin\mathcal{B}}\overline{\mathcal{J}_d(1,\bar\delta)},
\]
which is open, since the closures of finitely many sets are removed, with $\mu(\mathcal{I}')\ge\mu(\Omega)>0$. Approximating $\mathcal{I}'$ from inside by a finite disjoint union of small open cubes covering at least $\frac12\mu(\mathcal{I}')$, the pigeonhole principle yields one cube $Q_0\subset\mathcal{I}'$ with $\sum_{d\ge D'_0}\mu(Q_0\cap\mathcal{J}_d(1,\bar\delta))\le\frac1{50}\mu(Q_0)$ and $Q_0\cap\mathcal{J}_d(1,\bar\delta)=\emptyset$ for all $d<D'_0$ with $d\notin\{0\}\cup\mathcal{B}$.

Under $\T^D\hookrightarrow(S^1)^D\subset\R^{2D}$, each $\partial\mathcal{J}_d(1,\bar\delta)$ lies in three nonzero real-algebraic hypersurfaces of a fixed degree $\Delta$, independent of $d$. Subdivide $Q_0$ into $N^D$ sub-cubes of side $\varepsilon:=\operatorname{side}(Q_0)/N$. We claim that any nonzero trigonometric hypersurface $H=\{P=0\}\subset\T^D$ of degree at most $\Delta$ meets at most $C_{\mathrm{grid}}(D,\Delta)N^{D-1}$ sub-cubes, uniformly in $P$:
\begin{itemize}
\item For $D=1$, $P$ has at most $2\Delta$ zeros, which meet at most $4\Delta$ intervals.
\item For $D\ge2$, a sub-cube meeting $H$ either (i) strictly encloses a connected component of $H$ in its interior, which happens for at most $C_{\mathrm{MT}}(D,\Delta)$ sub-cubes by the Milnor--Thom theorem~\cite{Milnor64}, or (ii) meets $H$ on one of its $2D$ faces, along a grid hyperplane slice $S=\{x_i=c\}$. Since $P\not\equiv0$ has degree at most $\Delta$ in each coordinate, at most $2\Delta$ grid hyperplanes per axis are contained in $\{P=0\}$; they contribute at most $D\cdot(2\Delta)\cdot2N^{D-1}=4D\Delta N^{D-1}$ sub-cubes, or at most $8D\Delta N^{D-1}$ counting both sides of each face. On every remaining slice $S$ (where $P|_S\not\equiv0$), the $(D-1)$-dimensional case bounds the touched sub-cubes by $2C_{\mathrm{grid}}(D-1,\Delta)N^{D-2}$, and summing over the $D(N+1)$ slices gives $O_{D,\Delta}(N^{D-1})$.
\end{itemize}
Multiplying by the cube volume $\varepsilon^D$ shows that the sub-cubes of $Q_0$ meeting $\mathcal{J}_d(1,\bar\delta)$ have total volume at most $\mu(Q_0\cap\mathcal{J}_d(1,\bar\delta))+C'_{\mathrm{grid}}\varepsilon$. Set $K:=\big\lfloor\frac{\mu(Q_0)}{2C'_{\mathrm{grid}}\varepsilon}\big\rfloor$. Summing over $D'_0\le d\le K$, $d\notin\mathcal{B}$, these sub-cubes cover a total volume at most $\frac{52}{100}\mu(Q_0)<\mu(Q_0)$, which leaves a clean sub-cube $Q_\varepsilon\subset Q_0\subset\mathcal{I}$ of side $\varepsilon$. With $\varepsilon_1:=\operatorname{side}(Q_0)$ and $c_2:=\frac{\mu(Q_0)}{4C'_{\mathrm{grid}}}$, we have $c_2\varepsilon^{-1}\le K$ for all large $N$, which completes the proof.
\end{proof}

\subsection{Stabilizer subtorus and separation}

\begin{proof}[Proof of Lemma~\textup{\ref{lem:stabilizer}}]
We first verify that $\dim_\R Z(F_b)=\dim_\R Z_+(F_b)$ for every $b\in\Azero$. If $\min F_b<0<\max F_b$, connectedness of $\T^D$ forces $\partial\{F_b>0\}\subseteq Z_+(F_b)$ to separate two nonempty open sets, which gives $D-1\le\dim_\R Z_+(F_b)\le\dim_\R Z(F_b)\le D-1$. If $\min F_b=0<\max F_b$, then $F_b\ge0$ everywhere and $Z(F_b)$ has empty interior, so $Z_+(F_b)=Z(F_b)$.

(1) Let $V_1,\dots,V_s$ be the finitely many irreducible $k_0$-dimensional real-algebraic components of $\bigcup_{b\in\Azero}Z(F_b)$, each defined over $\Ralg$~\cite[Proposition~2.8.2]{BCR98}. Because $k_0=\dim_\R Z(F_b)$ is maximal, $V_0+t\subseteq Z(F_b)$ holds if and only if $V_0+t=V_j$ for some $j\in\{1,\dots,s\}$. If $V_0+t_1=V_j=V_0+t_2$, then $t_2-t_1\in H_0$. Hence each nonempty set $\{t:\ V_0+t=V_j\}$ is a single coset $t_j+H_0$, which is an $\Ralg$-algebraic subset of $(S^1)^D$; by Tarski's transfer principle ($\Ralg\preceq\R$) it contains an algebraic point $t_j\in\T^D(\Qbar)$. We have $H_0\subsetneq\T^D$, since $V_0\subsetneq\T^D$.

(2) If $h_1\ne h_2$ with $h_1\equiv h_2\pmod{q_0}$ both satisfy $h_i\thetat\in t_j+H_0$, then $(h_1-h_2)\thetat=m\theta\in H_0$ with $m\in\Z\setminus\{0\}$, whence $\T^D=\overline{\langle m\theta\rangle}\subseteq H_0$, contradicting $H_0\subsetneq\T^D$. Thus $|H_{\mathrm{bad}}(V_0)|\le sq_0$.

(3) Every closed subgroup $H_0\subsetneq\T^D$ is the common kernel of finitely many characters $\chi_\nu(t)=e^{ia^{(\nu)}\cdot t}$ with $a^{(\nu)}\in\Z^D\setminus\{0\}$, $1\le\nu\le L$. For each coset $t_j+H_0$ we have
\[
\operatorname{dist}_{\T^D}(h\thetat,t_j+H_0)\asymp\max_\nu|e^{ia^{(\nu)}\cdot(h\thetat-t_j)}-1|.
\]
Whenever $h\thetat\notin t_j+H_0$, at least one $\nu$ yields a nonzero two-term algebraic difference
\[
e^{ih(a^{(\nu)}\cdot\thetat)}e^{-ia^{(\nu)}\cdot t_j}-1\ne0,
\]
which is bounded below by $c_4(|h|+1)^{-C_{\mathrm{Mat}}}$ by Matveev's theorem~\cite{Matveev00}.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. Following extensive verification, the author stands unreservedly behind every result and claim in this paper and takes full responsibility for it.

\end{document}